\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{subcaption}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,positioning,calc}

\definecolor{NavyLink}{HTML}{1D3B60}
\definecolor{PlotBlue}{HTML}{1F4E79}
\definecolor{PlotRed}{HTML}{A63628}
\definecolor{PlotTeal}{HTML}{1E6B5C}
\definecolor{PlotSlate}{HTML}{5C6B7A}
\definecolor{PlotShade}{HTML}{EDF1F6}

\PassOptionsToPackage{hyphens}{url}
\usepackage[
  colorlinks=true,
  linkcolor=NavyLink,
  citecolor=NavyLink,
  urlcolor=NavyLink,
  pdftitle={Exact Direct-Sum Defects of the Planar Cut-Rank Integral on the Unit Square},
  pdfauthor={Chris Heddon}
]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{appendix}{Appendix}{Appendices}
\Crefname{appendix}{Appendix}{Appendices}

\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{0.14em \@plus\p@}%
    \setlength\@tempdima{1.5em}%
    \begingroup
      \parindent \z@ \rightskip \@pnumwidth
      \parfillskip -\@pnumwidth
      \leavevmode \bfseries
      \advance\leftskip\@tempdima
      \hskip -\leftskip
      #1\nobreak\hfil \nobreak\hb@xt@\@pnumwidth{\hss #2}\par
    \endgroup
  \fi}
\makeatother

\newcommand{\authororcid}{}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newtheorem{conjecture}[theorem]{Conjecture}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\best}{best}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Cfield}{\mathbb{C}}

\newcommand{\cC}{\mathcal{C}}

\newcommand{\cF}{\mathcal{F}}

\newcommand{\LeanMod}[1]{\texttt{\small #1}}

\title{\textbf{Exact Direct-Sum Defects of the Planar Cut-Rank Integral on the Unit Square}}
\author{%
  Chris Heddon\thanks{Independent Researcher, Chicago, IL.\ifx\authororcid\empty\else\ ORCID: \href{https://orcid.org/\authororcid}{\authororcid}.\fi}%
}
\date{December 15, 2026}

\begin{document}
\maketitle
\vspace{-1.8em}

\begin{abstract}
Place the four legs of a tensor over an arbitrary field $K$ at the vertices of the unit square and average the natural logarithm of its flattening rank over all planar threshold cuts using the angular Crofton weighting. In recent preprints on Euclidean and arithmetic tensor geometry, OpenAI introduces this cut-rank integral to motivate spectral prices and observes that it fails the direct-sum additivity law obeyed by points in Strassen's asymptotic spectrum. We study this failure on the unit square under the maximum benchmark $G_m$ and the log-sum-exp (spectral) benchmark $E_m$: we determine the maximum of $G_m$ at every integer dimension and count in the stated ranges, while for $E_m$ we give uniform finite-count bounds, exact results in selected small dimensions and counts, and the exact supremum over all finite counts for each integer $d \ge 6$. For $G_m$, Theorem~A computes the exact global maximum for every integer local dimension $d \ge 2$ and every count $m \ge 3$, simultaneously on the six-cut real face relaxation and on actual direct sums of $m$ nonzero arrays over every field $K$. The maximum exceeds the spectral allowance $2\log m$ by an explicit closed form $\best(d,m) > 0$, attained by either perpendicular full matchings or single-side wire tensors (with an $m \equiv 2 \pmod 4$ parity correction); for every $m \ge 3$ there is a unique transition in $d$, occurring between $d = 154$ and $d = 155$ at $m = 3$, with $d \ge 256$ uniform for single sides. For $E_m$, Theorem~B proves the joint growth law $\max E_m = \log d + 2(\sqrt{2}-1)\min(\log m, \tfrac{1}{2}\log d) + O(1)$ and, for every integer $d \ge 6$ and every field $K$, determines the exact supremum $F(d)$ over all nonempty finite direct sums of nonzero arrays: no finite $m$ attains $F(d)$ (via a $\sqrt{2}$ descent), explicit wire lists of length $m \ge 6\sqrt{d}$ lie within $36d/m^2$ of $F(d)$, and $F(d) - \sqrt{2}\log d \to 4s\log s + 2t\log(t/2)$ as $d \to \infty$, where $t = \sqrt{2}-1$ and $s = (1-t)/2$. We also obtain selected small-dimension spectral optima and even-count transitions ($2 \le d \le 6$), give a field-independent constructive re-proof of the planar six-cut rank cone of Cadney, Huber, Linden, and Winter (2014) and Song, Chen, Sun, and Hu (2023) with finite realization within factor~$12$, and record the complete 22-tuple binary rank catalogue. The principal optimization results hold over every field $K$ and are formalized in Lean~4.34.1 with Mathlib using only standard axioms; Section~6 distinguishes the formal declarations from mathematical deductions and numerical checks.
\end{abstract}

\vspace{-1.2em}
\setcounter{tocdepth}{1}
{\small\setlength{\parskip}{0pt}\tableofcontents}
\clearpage

\section{Introduction}\label{sec:intro}

\subsection{Background and motivation}

In Strassen's theory of the asymptotic spectrum of tensors~\cite{strassen1988,wigderson2026}, a spectral point is a real-valued monotone homomorphism from the semiring of tensors (under direct sum and tensor product) to $\R_{\ge 0}$. For an ordered $k$-party tensor $T$ over a field $K$, every spectral point $\phi$ satisfies both multiplicativity on tensor products and additivity on direct sums:
\[
  \phi(T_1 \oplus \cdots \oplus T_m) = \sum_{j=1}^m \phi(T_j).
\]
In particular, for nonzero summands $T_1,\dots,T_m$, passing to logarithms shows that any spectral point (such as, for complex tensors, the quantum functionals of~\cite{christandl2023}) obeys the log-sum-exp identity
\begin{equation}\label{eq:spectral-law}
  \log \phi\!\left(\bigoplus_{j=1}^m T_j\right) = \log \sum_{j=1}^m \exp\bigl(\log \phi(T_j)\bigr) \le \max_{1 \le j \le m} \log \phi(T_j) + \log m.
\end{equation}

In two preprints on Euclidean and arithmetic tensor geometry~\cite{openai2026euclidean,openai2026arithmetic}, OpenAI introduces geometric cut-rank averages that embed the $k$ legs of a tensor at points $p_1,\dots,p_k \in \R^n$ and average the logarithm of flattening ranks over random linear threshold cuts (equivalently, using Gaussian or angular Crofton projections~\cite{santalo2004}; compare also the diversity framework of Bryant and Tupper~\cite{bryant2012}). When the points carry total cut weight $W$ (half the planar hull perimeter in this normalization), the logarithmic spectral law corresponding to~\eqref{eq:spectral-law} for a pre-log price $C$ of total weight $W$ predicts (for nonzero summands)
\[
  C\!\left(\bigoplus_{j=1}^m T_j\right) \le W \log \sum_{j=1}^m \exp\bigl(C(T_j)/W\bigr) \le \max_{1 \le j \le m} C(T_j) + W \log m.
\]
In~\cite[Section~1.1]{openai2026euclidean}, one horizontal and one vertical binary wire on the square give a nonadditive geometric mean for the two midline cuts. In~\cite[Section~2, p.~7]{openai2026arithmetic}, OpenAI explains why the Gaussian cut integral does not suffice for a trace or spectral point: because the maximizing summand can vary from cut to cut, the cut integral of a direct sum can exceed the largest summand integral plus $W \log m$ by an unbounded amount (illustrated there on a three-point line).

Our goal in this paper is to quantify this direct-sum failure on the unit square over every base field $K$ (including finite fields): we determine the maximum of $G_m$ at every integer local dimension and count in the stated ranges, while for $E_m$ we give uniform finite-count bounds, exact results in selected small dimensions and counts, and the exact supremum over all finite counts for each integer $d \ge 6$.

Let the four tensor legs $A, B, C, D$ lie cyclically at the corners $(0,0)$, $(1,0)$, $(1,1)$, $(0,1)$ of the unit square. Throughout the paper all logarithms are natural unless explicitly converted to bits (dividing by $\log 2$). As proved in \cref{sec:setup} from the angular Crofton integral, the six planar bipartitions of $\{A,B,C,D\}$ receive strictly positive weights
\begin{equation}\label{eq:square-weights}
  t := \sqrt{2} - 1 \approx 0.414214, \qquad s := \frac{1-t}{2} = 1 - \frac{\sqrt{2}}{2} \approx 0.292893,
\end{equation}
with each singleton cut $A|BCD, B|CDA, C|DAB, D|ABC$ receiving weight $s$, each adjacent balanced cut $AB|CD, BC|DA$ receiving weight $t$, and the opposite diagonal cut $AC|BD$ receiving weight $0$. The total weight is $W = 4s + 2t = 2$.

For a nonzero four-party coefficient array $X$ over a field $K$ with local index sizes at most $d$, write
\[
  r(X) = \bigl(r_A(X),\, r_B(X),\, r_C(X),\, r_D(X),\, r_{AB}(X),\, r_{BC}(X)\bigr) \in \N_{>0}^6
\]
for the ranks of its six planar matrix flattenings, and let $x(X) = (\log r_i(X))_{i=0}^5 \in \R_{\ge 0}^6$ be its natural log-rank profile. Its unit-square cut-rank score is
\begin{equation}\label{eq:score-def}
  C(x) := s(x_0 + x_1 + x_2 + x_3) + t(x_4 + x_5).
\end{equation}
For $m \ge 1$ profiles $x^{(1)},\dots,x^{(m)} \in \R^6$, define their coordinatewise log-sum-exp aggregate
\[
  z_i := \log \sum_{j=1}^m e^{x^{(j)}_i} \qquad (0 \le i \le 5),
\]
which, when $x^{(j)} = x(X_j)$ for nonzero arrays $X_1,\dots,X_m$ over any field $K$, coincides identically with the log-rank profile of the tagged block direct sum $\bigoplus_{j=1}^m X_j$ (\cref{prop:crofton-direct-sum}). We measure the failure of direct-sum additivity by two defect functionals:
\begin{align}
  G_m\bigl(x^{(1)},\dots,x^{(m)}\bigr) &:= C(z) - \max_{1 \le j \le m} C\bigl(x^{(j)}\bigr), \label{eq:Gm-def} \\
  E_m\bigl(x^{(1)},\dots,x^{(m)}\bigr) &:= C(z) - 2 \log \sum_{j=1}^m \exp\!\bigl(C(x^{(j)})/2\bigr). \label{eq:Em-def}
\end{align}
The \emph{max defect} $G_m$ compares the aggregate score against the largest input score; subtracting the spectral allowance $2\log m$ gives the adjusted excess $G_m - 2\log m \le E_m$, with equality whenever all $m$ summands share the same score. The \emph{spectral defect} $E_m$ subtracts the exact benchmark that a genuine spectral price of total weight $W = 2$ would satisfy with equality.

\subsection{Main results}\label{sec:main-results}

To state our two main theorems concisely, define for real $D > 0$, integer $m \ge 1$, and integer $0 \le k \le m$ the excess function
\begin{equation}\label{eq:Jm-def}
  J_m(D, k) := \log\!\left(1 + \frac{k(m-k)}{m^2}\frac{(D-1)^2}{D}\right),
\end{equation}
and set $h := \lfloor m/2 \rfloor$. Define the two competing family excesses at dimension $d$ and count $m \ge 3$:
\begin{align}
  \Phi_{\mathrm{match}}(d, m) &:= t\, J_m(d^2, h), \label{eq:phi-match} \\
  \Phi_{\mathrm{side}}(d, m) &:= \begin{cases}
    s\, J_m(d, h-1) + (1-s)\, J_m(d, h), & \text{if } m \equiv 2 \pmod 4, \\
    J_m(d, h), & \text{otherwise},
  \end{cases} \label{eq:phi-side} \\
  \best(d, m) &:= \max\bigl\{\Phi_{\mathrm{match}}(d, m),\, \Phi_{\mathrm{side}}(d, m)\bigr\}. \label{eq:best-def}
\end{align}
Notice that $m \equiv 2 \pmod 4$ with $m \ge 3$ forces $m \ge 6$, so $h - 1 \ge 2$ never underflows.

Let $\cF(L) \subset \R^6$ denote the \emph{real face relaxation} at budget $L = \log d > 0$: the polytope of profiles $x = (x_0,x_1,x_2,x_3,x_4,x_5) \in \R^6$ satisfying $x_0,x_1,x_2,x_3 \in [0, L]$ and the four multiplicative-rank triangle inequalities
\begin{equation}\label{eq:face-relaxation}
  \begin{aligned}
    |x_0 - x_1| &\le x_4 \le x_0 + x_1, &\qquad |x_2 - x_3| &\le x_4 \le x_2 + x_3, \\
    |x_1 - x_2| &\le x_5 \le x_1 + x_2, &\qquad |x_3 - x_0| &\le x_5 \le x_3 + x_0.
  \end{aligned}
\end{equation}
Every nonzero four-party array over any field $K$ with local dimensions at most $d$ has its log-rank profile inside $\cF(\log d)$. For $m = 2$, the exact maximum of both $G_2 - 2\log 2$ and $E_2$ is $2t\log\bigl((d^2+1)/(2d)\bigr)$, uniquely attained in log-rank profile by the two perpendicular full matchings (\cref{thm:two-summands}). For $m \ge 3$, the two adjusted optima can differ.

\begin{theoremA}[Global max defect and family crossover on the unit square]\label{thm:A}
Let $d \ge 2$ and $m \ge 3$ be integers, $L = \log d$, and $h = \lfloor m/2 \rfloor$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{Real relaxation.} On the face relaxation $\cF(L)^m$, the maximum of the max defect $G_m$ is attained and equals
  \[
    \max_{x^{(1)},\dots,x^{(m)} \in \cF(L)} G_m\bigl(x^{(1)},\dots,x^{(m)}\bigr) = 2\log m + \best(d, m).
  \]
  Moreover, there exists a maximizing $m$-tuple whose entries are either all single-side profiles at size $d$ or all perpendicular full-matching profiles at size $d$.
  \item \emph{Arbitrary-field tensor arrays.} For every field $K$, the exact maximum of $G_m$ over all $m$-tuples of nonzero four-party arrays over $K$ with local dimensions at most $d$ (each summand having its own four finite index sets of size at most $d$) is likewise attained and equals $2\log m + \best(d, m)$. The proof attains this maximum using size-$d$ wire arrays and dimension-one factors.
  \item \emph{Unique family crossover.} For every integer $m \ge 3$, writing $x = (d-1)^2/d$, the difference $\Phi_{\mathrm{side}}(d, m) - \Phi_{\mathrm{match}}(d, m)$ has a unique positive root $x^*(m) \in (1, 256)$; it is strictly negative on $(0, x^*(m))$ and strictly positive on $(x^*(m), \infty)$. In particular, single-side wires strictly beat full matchings whenever $d \ge 256$ (uniformly for all $m \ge 3$). At $m = 3$, the exact integer transition occurs between $d = 154$ and $d = 155$: for every integer $d \ge 2$,
  \[
    \Phi_{\mathrm{side}}(d, 3) < \Phi_{\mathrm{match}}(d, 3) \iff d \le 154, \qquad
    \Phi_{\mathrm{match}}(d, 3) < \Phi_{\mathrm{side}}(d, 3) \iff d \ge 155.
  \]
\end{enumerate}
\end{theoremA}

For the spectral defect $E_m$, mixtures of summands with \emph{unequal} scores can strictly outperform every equal-score family. Already at $d = 4$ and $m = 3$, combining the two full matchings with a single-side wire strictly beats the repeated matching triple over every field $K$ (\cref{prop:d4-separation}). As both $d$ and $m$ vary, the spectral defect saturates at the square-root scale $m \asymp \sqrt{d}$. For each fixed integer $d \ge 6$, the optimal spectral defect tends to $F(d)$ as $m \to \infty$, without attaining it at any finite count.

\begin{theoremB}[Joint spectral growth law and unattained array supremum]\label{thm:B}
Recall $t = \sqrt{2}-1$ and $s = (1-t)/2$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{Joint spectral growth.} For all integers $d \ge 2$ and $m \ge 3$, define
  \[
    T(d, m) := \log d + 2t \min\!\left(\log m,\, \frac{\log d}{2}\right).
  \]
  Every $m$-tuple in $\cF(\log d)^m$ satisfies $E_m \le T(d,m)$, and there exists an integer wire $m$-tuple in $\cF(\log d)^m$ satisfying $E_m \ge T(d,m) - 2\log 10$. Consequently, along any sequence $(d_n, m_n)$ with $d_n \to \infty$, eventually $m_n \ge 3$, and $\log m_n / \log d_n \to \alpha \in \R$, the normalized supremum satisfies
  \[
    \frac{\sup E_{m_n}}{\log d_n} \longrightarrow 1 + 2t \min\!\left(\alpha,\, \frac{1}{2}\right).
  \]
  \item \emph{Exact unattained supremum on arbitrary-field arrays.} For each integer $d \ge 6$, set
  \begin{equation}\label{eq:Fd-params}
    z := \sqrt{d}, \quad N := \frac{z + 1/z}{2}, \quad M := \frac{d + 1/d}{2}, \quad \eta := 2N + 1, \quad D := \eta + M,
  \end{equation}
  and define
  \begin{equation}\label{eq:Fd-def}
    X(d) := \frac{2s D}{\eta}, \qquad Y(d) := t D, \qquad F(d) := 4s\log X(d) + 2t\log Y(d).
  \end{equation}
  Then for every field $K$ and every integer $d \ge 6$:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
    \item Every nonempty finite tuple $T = (T_1,\dots,T_m)$ ($m \ge 1$) of nonzero four-party arrays over $K$ with local dimensions at most $d$ satisfies the \emph{strict} inequality $E_m(T) < F(d)$.
    \item $F(d)$ is the exact least upper bound of $E_m(T)$ over all finite $m \ge 1$ and all such arrays over $K$.
    \item For every integer $m \ge 6\sqrt{d}$, there exists a tuple $T$ of $m$ wire arrays over $K$ (drawn from the two full matchings and four single sides at size $d$) such that
    \[
      F(d) - \frac{36d}{m^2} \le E_m(T) < F(d).
    \]
  \end{enumerate}
  Furthermore, as integer $d \to \infty$,
  \[
    F(d) - \sqrt{2}\log d \longrightarrow c_{\sup} := 4s\log s + 2t\log(t/2) \approx -2.743005\textup{ nats } (-3.957320\textup{ bits}),
  \]
  with the explicit two-sided estimate $0 \le F(d) - \sqrt{2}\log d - c_{\sup} \le 6/\sqrt{d}$ for all integer $d \ge 6$.
\end{enumerate}
\end{theoremB}

Part~(ii) of Theorem~B reveals a notable structural feature of the planar cut-rank integral: over every field $K$, the supremum of $E_m$ across all finite direct sums is controlled by a single linear supporting line in normalized rank space joining the full-matching point $(1, M)$ to the single-side point $(N, N)$, yet the unique tangency point $(X(d), Y(d))$ forces an irrational ratio $\eta a = \sqrt{2}\, b$ between the aggregate site and balanced integer ranks, so no finite direct sum can ever achieve $F(d)$.

\subsection{Related work}\label{sec:related}

Our study sits at the intersection of asymptotic tensor geometry, multipartite rank inequalities, and formal proof verification.

\paragraph{Euclidean and arithmetic tensor geometry.}
The direct-sum defect problem originates in OpenAI's two preprints~\cite{openai2026euclidean,openai2026arithmetic}. In~\cite[Section~1.1]{openai2026euclidean}, one horizontal and one vertical binary wire on the square give a nonadditive geometric mean for the two midline cuts; in~\cite[Section~2, p.~7]{openai2026arithmetic}, the Gaussian cut integral is presented as an explicit non-example of a spectral price and set aside in favor of genuine spectral points (developed further in~\cite[Sections~3.1 and~5.1]{openai2026arithmetic}). In contrast, universal spectral points such as, for complex tensors, the quantum functionals of Christandl, Vrana, and Zuiddam~\cite{christandl2023} satisfy~\eqref{eq:spectral-law} identically.

Several contemporaneous preprints study adjacent questions in this program: Diao~\cite{diao2026} analyzes the Strassen spectrum of stabilizer states and uses the same Gaussian cut integral on abelian codes, and Bulgaru~\cite{bulgaru2026} bounds rank costs of the tensor swap via geometric means of two cut ranks. Tomar~\cite{tomar2026} derives three-tensor and graph-tensor rank results, most verified in Lean modulo stated inputs. Sra~\cite{sra2026} derives sharp multiquadratic composition bounds conditional on the Euclidean price theorem and the integral crossing lemma. Liu~\cite{liu2026} gives uniform exponent bounds for asymptotic tensor rank. Zhou~\cite{zhou2026} studies the geometry associated with spectral points and proves path-connectedness of the spectrum. To our knowledge, none of these works computes the exact finite-count max defects $G_m$, the family crossover, or the unattained spectral supremum $F(d)$ on the unit square.

\paragraph{Four-party rank cones and binary classification.}
For a support bound valid uniformly from $d = 6$ onward in Theorem~B, we use the crossing rank inequality
\begin{equation}\label{eq:crossing-ineq}
  r_A \le r_{AB}\, r_{BC}
\end{equation}
and its cyclic rotations, which exclude the spurious corner $(L,L,L,L,0,0)$ of the face relaxation~\eqref{eq:face-relaxation}. Over $\Cfield$, \eqref{eq:crossing-ineq} is Theorem~1 of Cadney, Huber, Linden, and Winter~\cite{cadney2014} (written there as $r_A \le r_{AB} r_{AC}$; relabeling $C$ and $D$ and using $r_{AD} = r_{BC}$ gives~\eqref{eq:crossing-ineq}). The full complex four-party $0$-R\'enyi (log-rank) cone was conjectured in~\cite[Section~V, Hypothesis~1]{cadney2014} and completed by Song, Chen, Sun, and Hu~\cite{song2023}, resolving IQOQI Open Quantum Problem~41~\cite{oqp41}. In \cref{sec:six-cut-cone}, we give a field-independent constructive re-proof of the six-coordinate planar projection of this cone over arbitrary fields $K$ (including finite fields), together with an explicit finite realization bracket within factor~$12$; the cone inequalities themselves are prior art of~\cite{cadney2014,song2023}.

Similarly, our binary four-party rank catalogue in \cref{app:binary} sits alongside the extensive literature classifying four-qubit states over $\Cfield$ up to stochastic local operations and classical communication (SLOCC), including Verstraete, Dehaene, De Moor, and Verschelde~\cite{verstraete2002}, Li and Li~\cite{li2012}, and Gharahi, Mancini, and Ottaviani~\cite{gharahi2020}. Multiple SLOCC orbits can share a six-cut rank tuple; our contribution in \cref{app:binary} is solely the field-independent classification of all $22$ six-cut rank tuples at local dimension at most~$2$ via uniform zero-one pivot certificates verified in Lean.

\subsection{Scope and explicit limitations}\label{sec:limitations}

To keep all claims mathematically precise and strictly aligned with our formal proofs, we highlight what is \emph{not} claimed:
\begin{enumerate}[leftmargin=2em]
  \item \emph{Framing relative to~\cite{openai2026arithmetic}.} OpenAI's Section~2 presents the cut integral as a non-example of a spectral price and poses no open problem here; our paper determines the exact magnitude of that direct-sum failure on the unit square.
  \item \emph{No uniqueness claim in Theorem~A.} Theorem~A proves attainment within either the single-side family or the full-matching family, but leaves open whether other profiles or mixed families can tie $2\log m + \best(d,m)$.
  \item \emph{Integer dimensions in Theorem~A.} Both parts~(i) and~(ii) of Theorem~A require integer $d \ge 2$ (even on the real relaxation $\cF(\log d)$). Whether the two-family formula holds on $\cF(\log d)$ for non-integer real $d > 1$ remains open (\cref{conj:real-d}).
  \item \emph{Scope of the $154 \to 155$ crossover.} The exact integer switch at $d = 154 \to 155$ applies strictly to the max benchmark $G_3$ at $m = 3$. It does not apply to the spectral benchmark $E_3$, where a mixed wire triple already beats pure matchings at $d = 4$ (\cref{prop:d4-separation}).
  \item \emph{Non-optimality of auxiliary constants.} The thresholds $d \ge 256$ (see \cref{rem:sharp-155} for the sharp uniform threshold $d \ge 155$), $m \ge 6\sqrt{d}$, the approximation constant $36d/m^2$, the remainder constant $6/\sqrt{d}$ (compared to the asymptotic leading term $2\sqrt{2}/\sqrt{d}$), and the additive gap $2\log 10$ in Theorem~B(i) are explicit sufficient bounds, not asserted sharp.
  \item \emph{Standalone declarations versus compositions.} The principal optimization results are formalized in Lean~4.34.1 with Mathlib~\cite{demoura2021,mathlib2020}; \cref{sec:formalization} distinguishes the formal declarations from mathematical deductions, cross-module compositions (such as substituting the Crofton weights evaluated in \LeanMod{CroftonAndDirectSum} into the closed-form weight statements of \LeanMod{TheoremA} and \LeanMod{TheoremB}), and numerical checks.
\end{enumerate}

\section{Planar Cut-Rank Geometry, Direct Sums, and the Six-Cut Cone}\label{sec:setup}

\subsection{Angular Crofton weights on the unit square}

Fix four vertices $A = (0,0)$, $B = (1,0)$, $C = (1,1)$, $D = (0,1)$ in $\R^2$. For each angle $\theta \in [0, 2\pi]$, project the four vertices onto the unit direction $u(\theta) = (\cos\theta, \sin\theta)$:
\[
  p_A(\theta) = 0, \qquad p_B(\theta) = \cos\theta, \qquad p_C(\theta) = \cos\theta + \sin\theta, \qquad p_D(\theta) = \sin\theta.
\]
For a nontrivial bipartition $S \mid S^c$ of $\{A,B,C,D\}$, the set of thresholds $\tau \in \R$ separating $S$ strictly below $S^c$ has Lebesgue length $\max\bigl(0,\, \min_{v \in S^c} p_v(\theta) - \max_{v \in S} p_v(\theta)\bigr)$. Summing both orientations gives the symmetric threshold span
\[
  \ell_S(\theta) := \max\!\Bigl(0,\, \min_{v \in S^c} p_v(\theta) - \max_{v \in S} p_v(\theta)\Bigr)
                  + \max\!\Bigl(0,\, \min_{v \in S} p_v(\theta) - \max_{v \in S^c} p_v(\theta)\Bigr).
\]
Following the planar normalization in~\cite{openai2026arithmetic} (so that a unit segment has total price~$1$), define the weight of the bipartition $S \mid S^c$ by
\begin{equation}\label{eq:crofton-integral}
  w_S := \frac{1}{4}\int_0^{2\pi} \ell_S(\theta)\, d\theta.
\end{equation}
Evaluating~\eqref{eq:crofton-integral} over the seven nontrivial bipartitions of the unit square yields the following exact weights (verified in \LeanMod{SquareCutRank.CroftonAndDirectSum}).

\begin{proposition}[Unit-square Crofton weights and direct-sum rank additivity]\label{prop:crofton-direct-sum}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{Crofton weights.} For the unit square, the seven threshold integrals~\eqref{eq:crofton-integral} in the order $A$, $B$, $C$, $D$, $AB|CD$, $BC|DA$, $AC|BD$ equal
  \[
    (s,\, s,\, s,\, s,\, t,\, t,\, 0), \qquad t = \sqrt{2}-1, \quad s = \frac{1-t}{2} = 1 - \frac{\sqrt{2}}{2},
  \]
  with total weight $W = 4s + 2t = 2$. In particular, the opposite-diagonal cut $AC|BD$ has weight~$0$. Moreover, the integrated projection ranges of the four unit sides equal~$1$, of the two diagonals equal $\sqrt{2}$, of each three-vertex subset equal $1 + \sqrt{2}/2$, and of the full square equal~$2$.
  \item \emph{Direct-sum additivity over arbitrary fields.} Let $K$ be any field, and let $X : A \times B \times C \times D \to K$ and $Y : E \times F \times G \times H \to K$ be four-party arrays on finite index sets. Define their tagged block direct sum $X \oplus Y : (A \sqcup E) \times (B \sqcup F) \times (C \sqcup G) \times (D \sqcup H) \to K$ by placing $X$ on the left tags, $Y$ on the right tags, and $0$ on all mixed tag patterns. Then for all six planar cuts $i \in \{0,\dots,5\}$,
  \[
    r_i(X \oplus Y) = r_i(X) + r_i(Y).
  \]
  For arrays on identical index sets, ordinary entrywise addition satisfies $r_i(X + Y) \le r_i(X) + r_i(Y)$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch]
For~(i), on each octant of $[0, 2\pi]$ the cyclic order of $(0, \cos\theta, \cos\theta+\sin\theta, \sin\theta)$ is fixed and $\ell_S(\theta)$ reduces to a linear combination of $\cos\theta$ and $\sin\theta$; the opposite-diagonal cut $AC|BD$ never admits a separating threshold because $p_A + p_C = p_B + p_D$ forces the convex hulls of $\{p_A, p_C\}$ and $\{p_B, p_D\}$ to overlap for every $\theta$. Integrating piecewise yields $s = 1 - \sqrt{2}/2$ and $t = \sqrt{2}-1$.

For~(ii), consider any singleton flattening $A|BCD$ or balanced flattening $AB|CD$ of $X \oplus Y$. Every mixed column tag (and, for balanced cuts, every mixed row tag) is identically zero. Deleting zero rows and columns preserves matrix rank and leaves the block-diagonal matrix $\mathrm{diag}(M_X, M_Y)$, whose rank equals $\rank(M_X) + \rank(M_Y)$ over every field $K$ (proved via split full-rank factorizations $M = P Q$ with one-sided inverses $LP = I$ and $QR = I$). Cyclic rotation yields all six cuts. Subadditivity of entrywise addition is standard matrix-rank subadditivity.
\end{proof}

\begin{remark}[Bridge from the integral to explicit weights]\label{rem:integral-bridge}
Because $w_{AC|BD} = 0$, the integral score $\sum_{S} w_S \log r_S(X)$ on any nonzero four-party array $X$ agrees identically with the six-coordinate linear form $C(x(X))$ in~\eqref{eq:score-def}. In our Lean formalization, \LeanMod{CroftonAndDirectSum} evaluates the angular integral~\eqref{eq:crofton-integral} directly, whereas \LeanMod{TheoremA} and \LeanMod{TheoremB} take the closed-form weights $(s,s,s,s,t,t)$ directly; identifying the two is a one-line substitution via \cref{prop:crofton-direct-sum}(i).
\end{remark}

\subsection{Four-party flattenings and wire tensor realizations}

Given finite index types $A,B,C,D$ and a four-party array $X : A \times B \times C \times D \to K$ over a field $K$, we define its six planar flattening matrices as:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item the four singleton flattenings $M_A \in K^{A \times (B \times C \times D)}$ and its three cyclic rotations $M_B, M_C, M_D$,
  \item the two adjacent balanced flattenings $M_{AB} \in K^{(A \times B) \times (C \times D)}$ and $M_{BC} \in K^{(B \times C) \times (D \times A)}$.
\end{itemize}
An array $X$ is \emph{$d$-valid} if it has at least one nonzero entry and $\max(|A|,|B|,|C|,|D|) \le d$. By folding the binary block direct sum of \cref{prop:crofton-direct-sum}(ii), any nonempty finite tuple $T = (T_1,\dots,T_m)$ of $d$-valid arrays has direct-sum log-rank profile $x(\bigoplus_{j=1}^m T_j)_i = \log \sum_{j=1}^m \exp(x(T_j)_i)$ for every $i \in \{0,\dots,5\}$.

To construct explicit tensor witnesses over \emph{every} field $K$, we use \emph{wire arrays}. For integers $p, q \ge 1$, define the horizontal wire array $H_K(p, q) : \mathrm{Fin}\, p \times \mathrm{Fin}\, p \times \mathrm{Fin}\, q \times \mathrm{Fin}\, q \to K$ by
\begin{equation}\label{eq:wire-def}
  H_K(p, q)(a, b, c, d) := \begin{cases}
    1, & \text{if } a = b \text{ and } c = d, \\
    0, & \text{otherwise},
  \end{cases}
\end{equation}
and let $\rho$ denote one cyclic shift of the four legs, $(\rho X)(b,c,d,a) := X(a,b,c,d)$.

\begin{lemma}[Wire realization over arbitrary fields, \LeanMod{WireRealization}]\label{lem:wire-realization}
For every field $K$ and all integers $p, q \ge 1$, the six planar flattening ranks of $H_K(p, q)$ and its cyclic rotation $\rho H_K(p, q)$ are
\[
  r\bigl(H_K(p, q)\bigr) = (p,\, p,\, q,\, q,\, 1,\, pq), \qquad
  r\bigl(\rho H_K(p, q)\bigr) = (p,\, q,\, q,\, p,\, pq,\, 1).
\]
In particular, at local dimension cap $d \ge 2$, the six distinguished wire types over $K$ are:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item the two \emph{full perpendicular matchings} $P_d := H_K(d, d)$ with rank tuple $(d,d,d,d,1,d^2)$ and $Q_d := \rho H_K(d, d)$ with rank tuple $(d,d,d,d,d^2,1)$, each of score $C = 2\log d$;
  \item the four \emph{single-side wires} $S_{AB} := H_K(d, 1)$, $S_{BC} := \rho H_K(1, d)$, $S_{CD} := H_K(1, d)$, and $S_{DA} := \rho H_K(d, 1)$, realizing the cyclic shifts $(d,d,1,1,1,d)$, $(1,d,d,1,d,1)$, $(1,1,d,d,1,d)$, and $(d,1,1,d,d,1)$, each of score $C = \log d$.
\end{itemize}
\end{lemma}

\begin{figure}[!htbp]
  \centering
  \begin{tikzpicture}[scale=0.92, >=Stealth]
    \begin{scope}[xshift=0cm]
      \node[anchor=south, font=\small\bfseries] at (1.55, 3.48) {(a) Unit square and cuts};
      \draw[thick, PlotSlate!70] (0,0) rectangle (3.1,3.1);
      \draw[dotted, thick, PlotSlate!80] (0,0) -- (3.1,3.1);
      \draw[dashed, thick, PlotBlue] (-0.32,1.55) -- (3.42,1.55);
      \node[font=\scriptsize, text=PlotBlue, align=center, anchor=north] at (2.33, 1.46) {$AB|CD$\\[-1pt]$w=t$};
      \draw[dashed, thick, PlotRed] (1.55,-0.32) -- (1.55,3.42);
      \node[font=\scriptsize, text=PlotRed, align=center, anchor=east] at (1.44, 2.33) {$BC|DA$\\[-1pt]$w=t$};
      \draw[thick, PlotTeal] (-0.18,0.92) -- (0.92,-0.18);
      \node[font=\scriptsize, text=PlotTeal, anchor=south west, inner sep=1pt] at (0.14, 0.68) {$s$};
      \foreach \x/\y/\lbl/\pos in {0/0/$A$/below left, 3.1/0/$B$/below right, 3.1/3.1/$C$/above right, 0/3.1/$D$/above left}{
        \fill[NavyLink] (\x,\y) circle (2.6pt);
        \node[\pos=2pt, font=\small\bfseries, text=NavyLink] at (\x,\y) {\lbl};
      }
      \node[font=\scriptsize, text=PlotSlate, align=center] at (1.55, -0.82) {$s = 1 - \frac{\sqrt{2}}{2},\;\; t = \sqrt{2}-1,\;\; 4s+2t=2$\\[2.5pt]$AC|BD$ has weight $0$};
    \end{scope}

    \begin{scope}[xshift=5.3cm]
      \node[anchor=south, font=\small\bfseries] at (2.10, 3.48) {(b) Full matchings $P_d, Q_d$};

      \draw[PlotSlate!45] (0.15,1.90) rectangle (1.35,3.10);
      \draw[line width=2pt, PlotBlue] (0.15,1.90) -- (1.35,1.90);
      \draw[line width=2pt, PlotBlue] (0.15,3.10) -- (1.35,3.10);
      \foreach \x/\y in {0.15/1.90, 1.35/1.90, 1.35/3.10, 0.15/3.10} \fill[NavyLink] (\x,\y) circle (1.9pt);
      \node[font=\scriptsize, text=PlotBlue] at (0.75, 2.50) {$P_d$};
      \node[font=\scriptsize, anchor=west, align=left] at (1.55, 2.50) {$AB \otimes CD$\\$(d,d,d,d,1,d^2)$};

      \draw[PlotSlate!45] (0.15,0.35) rectangle (1.35,1.55);
      \draw[line width=2pt, PlotRed] (0.15,0.35) -- (0.15,1.55);
      \draw[line width=2pt, PlotRed] (1.35,0.35) -- (1.35,1.55);
      \foreach \x/\y in {0.15/0.35, 1.35/0.35, 1.35/1.55, 0.15/1.55} \fill[NavyLink] (\x,\y) circle (1.9pt);
      \node[font=\scriptsize, text=PlotRed] at (0.75, 0.95) {$Q_d$};
      \node[font=\scriptsize, anchor=west, align=left] at (1.55, 0.95) {$BC \otimes DA$\\$(d,d,d,d,d^2,1)$};

      \node[font=\scriptsize, text=PlotSlate, align=center] at (2.10, -0.58) {Score $C = 2\log d$.\\Dominates $G_3$ for $2 \le d \le 154$.};
    \end{scope}

    \begin{scope}[xshift=10.8cm]
      \node[anchor=south, font=\small\bfseries] at (1.45, 3.48) {(c) Single-side wires};
      \draw[PlotSlate!45] (0,1.90) rectangle (1.15,3.05);
      \draw[line width=2pt, PlotTeal] (0,1.90) -- (1.15,1.90);
      \foreach \x/\y in {0/1.90, 1.15/1.90, 1.15/3.05, 0/3.05} \fill[NavyLink] (\x,\y) circle (1.8pt);
      \node[font=\scriptsize] at (0.575, 2.475) {$S_{AB}$};
      \draw[PlotSlate!45] (1.75,1.90) rectangle (2.90,3.05);
      \draw[line width=2pt, PlotTeal] (2.90,1.90) -- (2.90,3.05);
      \foreach \x/\y in {1.75/1.90, 2.90/1.90, 2.90/3.05, 1.75/3.05} \fill[NavyLink] (\x,\y) circle (1.8pt);
      \node[font=\scriptsize] at (2.325, 2.475) {$S_{BC}$};
      \draw[PlotSlate!45] (0,0.35) rectangle (1.15,1.50);
      \draw[line width=2pt, PlotTeal] (0,1.50) -- (1.15,1.50);
      \foreach \x/\y in {0/0.35, 1.15/0.35, 1.15/1.50, 0/1.50} \fill[NavyLink] (\x,\y) circle (1.8pt);
      \node[font=\scriptsize] at (0.575, 0.925) {$S_{CD}$};
      \draw[PlotSlate!45] (1.75,0.35) rectangle (2.90,1.50);
      \draw[line width=2pt, PlotTeal] (1.75,0.35) -- (1.75,1.50);
      \foreach \x/\y in {1.75/0.35, 2.90/0.35, 2.90/1.50, 1.75/1.50} \fill[NavyLink] (\x,\y) circle (1.8pt);
      \node[font=\scriptsize] at (2.325, 0.925) {$S_{DA}$};

      \node[font=\scriptsize, text=PlotSlate, align=center] at (1.45, -0.58) {Shifts of $(d,d,1,1,1,d)$, score $\log d$.\\Dominates $G_3$ for $d \ge 155$.};
    \end{scope}
  \end{tikzpicture}
  \caption{Geometry of the unit-square cut-rank integral and the two extremal wire tensor families of Theorem~A. Thick edges indicate maximally correlated rank-$d$ identity pairs between adjacent vertices.}
  \label{fig:square-geometry}
\end{figure}

\cref{fig:square-geometry} displays the unit-square Crofton cuts together with the two extremal wire families. Each singleton flattening of $H_K(p,q)$ contains an identity minor of full row rank, the $AB|CD$ matrix is the outer product of the two nonzero equality indicators, and $BC|DA$ is a permutation matrix; these facts hold over every field $K$.

\subsection{The six-cut planar rank cone over arbitrary fields}\label{sec:six-cut-cone}

For any nonzero four-party array $X$ over a field $K$, grouping two adjacent legs into one party reduces each face $(r_A, r_B, r_{AB})$ to a three-party tensor, whose flattening ranks obey the multiplicative triangle inequalities
\begin{equation}\label{eq:mult-faces}
  r_A \le r_B r_{AB}, \qquad r_B \le r_A r_{AB}, \qquad r_{AB} \le r_A r_B,
\end{equation}
and analogously for $(r_C, r_D, r_{AB})$, $(r_B, r_C, r_{BC})$, and $(r_D, r_A, r_{BC})$. Taking natural logarithms gives the four face constraints~\eqref{eq:face-relaxation} defining $\cF(L)$.

However, the four faces alone do not describe the asymptotic log-rank cone: the vector $(1,1,1,1,0,0)$ satisfies~\eqref{eq:face-relaxation} yet violates the crossing inequality~\eqref{eq:crossing-ineq}. As noted in \cref{sec:related}, over $\Cfield$ the crossing inequality is Theorem~1 of Cadney, Huber, Linden, and Winter~\cite{cadney2014}, and the full four-party $0$-R\'enyi cone was completed by Song, Chen, Sun, and Hu~\cite{song2023} (resolving~\cite{oqp41}). Here we record a self-contained, field-independent re-proof of the six-coordinate planar projection over every field $K$, with an explicit uniform finite realization factor~$12$ (\LeanMod{SquareCutRank.SixCutCone}). Define the \emph{planar six-cut cone} $\cC \subset \R_{\ge 0}^6$ by the four triangle faces~\eqref{eq:face-relaxation} together with
\begin{equation}\label{eq:cone-crossing}
  \max(x_0, x_1, x_2, x_3) \le x_4 + x_5.
\end{equation}

\begin{proposition}[Six-cut planar rank cone over arbitrary fields, \LeanMod{SixCutCone}]\label{prop:six-cut-cone}
Fix an arbitrary field $K$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{Necessity.} Every nonzero four-party array $X$ over $K$ has $x(X) \in \cC$.
  \item \emph{Uniform finite realization.} For every $x \in \cC$, there exists a nonzero four-party array $X$ over $K$ whose six planar flattening ranks $p = r(X)$ satisfy
  \[
    e^{x_i} \le p_i < 12\, e^{x_i} \qquad (0 \le i \le 5).
  \]
  \item \emph{Asymptotic characterization.} A vector $x \in \R^6$ is a coordinatewise limit $\lim_{n \to \infty} n^{-1} x(T_n)$ for a sequence of nonzero four-party arrays $T_n$ over $K$ if and only if $x \in \cC$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch]
For~(i), select a basis of actual columns of $M_{AB}$ indexed by $r_{AB}$ pairs $(c_\alpha, d_\alpha)$. For each selected pair, the resulting $A \times B$ slice of $X$ is a submatrix (up to transpose) of $M_{BC}$, hence has rank at most $r_{BC}$. Factoring $M_A$ through these $r_{AB}$ slices bounds $r_A \le r_{AB}\, r_{BC}$; cyclic rotation gives~\eqref{eq:cone-crossing}.

For~(ii), measure binary wire exponents in bits: an independent six-edge wire graph on $\{A,B,C,D\}$ with edge capacities $(e_{AB}, e_{BC}, e_{CD}, e_{DA}, e_{AC}, e_{BD}) \in \N^6$ realizes ranks $2^{y_i}$ over any field $K$ via tensor products of single-edge identity arrays, where
\begin{align*}
  y = \bigl(&e_{AB}+e_{DA}+e_{AC},\; e_{AB}+e_{BC}+e_{BD},\; e_{BC}+e_{CD}+e_{AC}, \\
            &e_{CD}+e_{DA}+e_{BD},\; e_{BC}+e_{DA}+e_{AC}+e_{BD},\; e_{AB}+e_{CD}+e_{AC}+e_{BD}\bigr).
\end{align*}
Given $x \in \cC$, set $k_i := \lceil x_i / \log 2 \rceil \in \N$; subadditivity of the ceiling preserves all triangle and crossing inequalities, so $k \in \cC \cap \N^6$. For each coordinate $i \in \{0,\dots,5\}$, we construct a single wire graph with exponent vector $y^{(i)} \le k$ attaining $y^{(i)}_i = k_i$:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item For singleton $i = 0$ (and cyclically $1,2,3$), place a star at $A$ with capacities $e_{AB} = \min(k_1, k_0, k_5)$, $e_{DA} = \min(k_3, k_0 - e_{AB})$, and $e_{AC} = k_0 - e_{AB} - e_{DA}$ (all other edges~$0$); the crossing constraint $k_0 \le k_4 + k_5$ together with the face inequalities $k_0 \le k_1 + k_4$, $k_4 \le k_2 + k_3$, and $k_0 \le k_3 + k_5$ ensures $y^{(0)} \le k$.
  \item For balanced cut $i = 4$ (and cyclically $5$), route $k_4$ units across $AB|CD$ via a $2 \times 2$ transportation plan with prescribed $A$- and $D$-marginals $e_1 = \max(0, k_4 - k_1)$ and $e_2 = \max(0, k_4 - k_2)$, incurring diagonal cost $|e_1 - e_2| \le k_5$.
\end{itemize}
Taking the tagged direct sum of these six wire arrays over $K$ adds ranks coordinatewise (\cref{prop:crofton-direct-sum}), yielding $2^{k_i} \le p_i \le 6 \cdot 2^{k_i}$. Since $e^{x_i} \le 2^{k_i} < 2 e^{x_i}$, we obtain $e^{x_i} \le p_i < 12 e^{x_i}$ simultaneously for all~$i$. Applying~(ii) to $nx$ and dividing logarithms by~$n$ gives $|n^{-1}\log p_i - x_i| < (\log 12)/n \to 0$; conversely, $\cC$ is a closed cone containing every normalized profile $n^{-1}x(T_n)$, establishing~(iii).
\end{proof}

\begin{remark}[Asymptotic cone versus finite rank obstructions]
\cref{prop:six-cut-cone} characterizes only the six planar coordinates (the seventh, zero-weight cut $AC|BD$ is projected out) and describes asymptotic scaling rather than exact finite realizability. At finite rank, a balanced rank of~$1$ forces a tensor product factorization: $r_{AB} = 1 \implies r_{BC} = r_A r_C$, and $r_{BC} = 1 \implies r_{AB} = r_B r_D$ (\cref{app:binary}). Thus $(2,2,2,2,1,2)$ cannot occur for any array over any field, even though $(\log 2,\log 2,\log 2,\log 2,0,\log 2) \in \cC$.
\end{remark}

\section{Two Summands on the Unit Square}\label{sec:two-summands}

Before addressing $m \ge 3$, we summarize the sharp two-summand theory on the unit square, which serves both as a baseline for Theorem~A and as the benchmark $2t\log M(d)$ in our small-dimension spectral analysis (\LeanMod{SquareCutRank.CroftonAndDirectSum}).

\begin{theorem}[Sharp two-summand bounds and stability on the square]\label{thm:two-summands}
Let $L > 0$, $t = \sqrt{2}-1$, and $s = (1-t)/2$, and let $P(L) = (L,L,L,L,0,2L)$ and $Q(L) = (L,L,L,L,2L,0)$ be the full perpendicular matching profiles.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{Increasing-convex hinge inequality.} For every pair $x, y \in \cF(L)$, write $\mu := \tfrac{1}{2}|C(x) - C(y)| < 2L$. Then for every function $F : [0, 2L] \to \R$ that is both convex and nondecreasing,
  \[
    s \sum_{i=0}^3 F(|x_i - y_i|) + t\bigl(F(|x_4 - y_4|) + F(|x_5 - y_5|)\bigr)
    \le (2 - 2t)\, F(\mu) + 2t\, F(2L).
  \]
  \item \emph{Sharp max and spectral defects.} For every pair $x, y \in \cF(L)$,
  \begin{equation}\label{eq:m2-max-stab}
    \begin{aligned}
      G_2(x, y) &+ \left(\frac{1}{2} - \frac{\log\cosh L}{2L}\right)|C(x)-C(y)|
        + (t-s)\frac{\log\cosh L}{2L}\sum_{i=0}^3 |x_i-y_i| \\
        &\le 2\log 2 + 2t\log\cosh L,
    \end{aligned}
  \end{equation}
  \begin{equation}\label{eq:m2-spec-stab}
    E_2(x, y) \le 2t\bigl(\log\cosh L - \log\cosh(\mu/2)\bigr) \le 2t\log\cosh L.
  \end{equation}
  Equality holds in $G_2(x,y) \le 2\log 2 + 2t\log\cosh L$ or in $E_2(x,y) \le 2t\log\cosh L$ if and only if $\{x, y\} = \{P(L), Q(L)\}$.
  \item \emph{Arbitrary-field array attainment.} For every field $K$ and every integer $d \ge 2$, setting $L = \log d$ so that $\cosh L = M(d) = (d^2+1)/(2d)$, every pair of $d$-valid arrays $X, Y$ over $K$ satisfies~\eqref{eq:m2-max-stab} and~\eqref{eq:m2-spec-stab}, and both global maxima $2\log 2 + 2t\log M(d)$ and $2t\log M(d)$ are attained over $K$ by the wire pair $(P_d, Q_d)$ (uniquely up to order in log-rank profile).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
Put $\delta_i := |x_i - y_i| \in [0, 2L]$ and $R := \sum_{i=0}^3 (\delta_i - \mu)_+$. By orienting $x, y$ according to their singleton sum and analyzing like-signed versus opposite-signed balanced-cut changes against the four face constraints~\eqref{eq:face-relaxation}, one establishes the tail inequality
\begin{equation}\label{eq:tail-hinge}
  \frac{3}{4} R + \max(\delta_4, \mu) + \max(\delta_5, \mu) \le 4L.
\end{equation}
Since $s / t = (2 - \sqrt{2})/(2(\sqrt{2}-1)) = \sqrt{2}/2 < 3/4$, the weighted sum of positive parts $s\sum_{i=0}^3(\delta_i - \mu)_+ + t\sum_{i=4}^5(\delta_i - \mu)_+$ is at most $t(4L - 2\mu) - (3t/4 - s)R$. Interpolating convexly between $F(\mu)$ and $F(2L)$ on $[\mu, 2L]$ and using monotonicity of $F$ on $[0, \mu]$ proves~(i).

Choosing the convex increasing function $F(r) := \log(1 + e^r) - r/2 = \log 2 + \log\cosh(r/2)$ yields $E_2(x,y) = \sum_i w_i F(\delta_i) - 2F(\mu)$, so~(i) immediately implies~\eqref{eq:m2-spec-stab}. Equality at the spectral ceiling $E_2(x,y) = 2t\log\cosh L$ forces $\mu = 0$ and $R = 0$ (hence $x_i = y_i$ for $0 \le i \le 3$); the signed differences $x_4 - y_4$ and $x_5 - y_5$ are then $2L$ and $-2L$ in some order, forcing $\{x, y\} = \{P(L), Q(L)\}$. For~\eqref{eq:m2-max-stab}, set $D_0 := \sum_{i=0}^3 \delta_i$ and $q := (\log\cosh L)/(2L)$, and orient the singleton sums so that $\sum_{i=0}^3 x_i \le \sum_{i=0}^3 y_i$. The two opposite face pairs give $2(x_j - y_j) + D_0 \le 4L$ for $j = 4, 5$; splitting by the signs of these differences gives $t(D_0 + \delta_4 + \delta_5) \le 4tL + |C(x) - C(y)|$. Applying the secant bound $\log\cosh(r/2) \le q r$ on $[0, 2L]$ and subtracting the larger price $\max(C(x), C(y))$ yields~\eqref{eq:m2-max-stab}. Part~(iii) follows from \cref{prop:crofton-direct-sum} and \cref{lem:wire-realization}.
\end{proof}

Already at $d = 2$, \cref{thm:two-summands}(iii) yields the sharp excess $2t\log(5/4) \approx 0.184858$ nats ($0.266694$ bits) above the two-bit spectral allowance, strictly positive over every field $K$.

\section{Proof of Theorem A: Global Max Defect and Family Crossover}\label{sec:thmA}

We now prove Theorem~A for all integers $d \ge 2$ and $m \ge 3$ (\LeanMod{SquareCutRank.MaxComparison} and \LeanMod{SquareCutRank.TheoremA}). The argument has four stages: (1)~an exact finite menu reduction for general nonnegative weights, (2)~exact optimization within the two competing wire families, (3)~proof of the unique crossover and $154 \to 155$ integer transition, and (4)~a five-anchor convex-envelope elimination of every mixed price layer.

\subsection{The exact finite menu principle}

\begin{lemma}[Finite menu principle, \LeanMod{MaxComparison}]\label{lem:finite-menu}
Let $w \in \R_{\ge 0}^6$ be arbitrary nonnegative weights, $L > 0$, $M > 0$, and $m \ge 1$. Write $C_w(x) := w \cdot x$ and $G_{m,w}(X) := C_w(z(X)) - \max_{1 \le j \le m} C_w(X_j)$. Define the finite corner set $V(L) \subset \cF(L)$ to consist of all $v \in \cF(L)$ with $v_0,v_1,v_2,v_3 \in \{0, L\}$, $v_4,v_5 \in \{0, L, 2L\}$, and the convention that if $v_0 = v_1 = v_2 = v_3 = L$ then $v_4, v_5 \in \{0, 2L\}$ (direct enumeration gives $|V(L)| = 15$). For each corner price $c \in C_w(V(L))$, form the finite slice set
\[
  A_c := \left\{ a + \frac{c - C_w(a)}{C_w(b) - C_w(a)}(b - a) : a, b \in V(L),\; C_w(a) \le c \le C_w(b) \right\},
\]
taking $a$ itself whenever $C_w(a) = C_w(b)$, and form the finite menu $\mathrm{Menu}(w, L, m) := \bigcup_{c \in C_w(V(L))} A_c^m$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item Every linear functional on $\cF(L)$ attains its maximum on $V(L)$.
  \item Every tuple $Y \in \mathrm{Menu}(w, L, m)$ lies in $\cF(L)^m$, and for every $X \in \cF(L)^m$ there exists $Y \in \mathrm{Menu}(w, L, m)$ with $G_{m,w}(X) \le G_{m,w}(Y)$.
  \item For the spectral objective $C_w(z(X)) - M\log\sum_{j=1}^m \exp(C_w(X_j)/M)$, every $X \in \cF(L)^m$ is dominated by a tuple $Y \in \cF(L)^m$ having at least one entry in $V(L)$ and every entry on a chord $[a, b]$ between corners $a, b \in V(L)$ (the set $\mathrm{Spine}(w, L, m)$).
\end{enumerate}
\end{lemma}

\begin{proof}[Proof sketch]
For~(i), reflect coordinates to orient the two adjacent site sums; the remaining differences decompose into a star or a triangle of three edges (where converting the smallest common edge to twice a three-terminal corner preserves the budget), plus a balanced all-site remainder in $V(L)$.

At $X \in \cF(L)^m$, the supporting affine function of $Y \mapsto C_w(z(Y))$ has per-row gradient coefficients $\lambda_{ji} = w_i e^{X_{ji}} / \sum_{k=1}^m e^{X_{ki}} \ge 0$. For~(ii), let $c_{\max} := \max_j C_w(X_j)$ and first move each row $X_j$ toward $(L,L,L,L,2L,2L) \in \cF(L)$ until its price equals $c_{\max}$, leaving rows already at price $c_{\max}$ fixed; nonnegativity of $\lambda_{ji}$ ensures that the affine lower bound does not decrease. By~(i) and separation, the face polytope $\cF(L)$ is the convex hull of the corners $V(L)$. At fixed price $c_{\max}$, maximize each row's linear objective $\sum_i \lambda_{ji} y_i$ over convex weights on $V(L)$; the total-mass and price equations permit an extreme solution with at most two positive weights (at equal endpoint prices, choose the better endpoint). Varying the common price $c$ on the resulting joint feasibility interval makes the affine lower bound minus $c$ affine in $c$, so a maximizing endpoint places at least one row at a corner $v \in V(L)$, giving $Y \in A_{C_w(v)}^m \subset \mathrm{Menu}(w, L, m)$ with $G_{m,w}(X) \le G_{m,w}(Y)$. For~(iii), start at the original individual prices $C_w(X_j)$, choose chords there, and shift all prices by the same feasible increment $\tau$; the spectral penalty increases by precisely $\tau$, and choosing the better endpoint places at least one row in $V(L)$.
\end{proof}

\subsection{Two competing wire families and the parity correction}

\begin{lemma}[Exact two-family phase diagram, \LeanMod{MaxComparison}]\label{lem:two-families}
Let $d \ge 1$ be real and $m \ge 3$ be an integer, with $h = \lfloor m/2 \rfloor$. For real $d$, the family names in this lemma denote formal rank vectors; for integer $d$, they have the wire realizations of \cref{lem:wire-realization}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{Full matchings.} If $a$ copies of $P_d$ and $b = m - a$ copies of $Q_d$ are summed, all summands have price $2\log d$ and both $G_m - 2\log m$ and $E_m$ equal $t\, J_m(d^2, a)$. Its maximum over $0 \le a \le m$ is $\Phi_{\mathrm{match}}(d, m) = t\, J_m(d^2, h)$, attained at $a = h$.
  \item \emph{Single-side wires.} If $a, b, c, e \in \N$ copies of $S_{AB}, S_{BC}, S_{CD}, S_{DA}$ are summed ($a+b+c+e = m$), all summands have price $\log d$ and both $G_m - 2\log m$ and $E_m$ equal
  \[
    s\bigl(J_m(d, a+e) + J_m(d, a+b)\bigr) + t\, J_m(d, b+e).
  \]
  Its maximum over $a+b+c+e = m$ is $\Phi_{\mathrm{side}}(d, m)$ in~\eqref{eq:phi-side}.
  \item \emph{Uniform dominance at $d \ge 256$.} Whenever $d \ge 256$ and $m \ge 3$, $\Phi_{\mathrm{match}}(d, m) < \Phi_{\mathrm{side}}(d, m)$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof sketch]
For~(i), the aggregate singleton ranks all equal $md$ while the two balanced ranks equal $a + bd^2$ and $ad^2 + b$. Multiplying the two balanced ranks gives
\[
  \frac{(a + bd^2)(ad^2 + b)}{m^2 d^2} = 1 + \frac{ab}{m^2}\frac{(d^2 - 1)^2}{d^2},
\]
whose logarithm multiplied by $t$ is $t\, J_m(d^2, a)$, maximized when $a(m-a)$ is largest, i.e., at $a = h$.

For~(ii), the six aggregate ranks are
\[
  \bigl(b+c+(a+e)d,\; c+e+(a+b)d,\; a+e+(b+c)d,\; a+b+(c+e)d,\; a+c+(b+e)d,\; b+e+(a+c)d\bigr).
\]
Pairing opposite singletons $(A, C)$ and $(B, D)$ and the two balanced cuts yields the exact formula
\[
  s\bigl(J_m(d, a+e) + J_m(d, a+b)\bigr) + t\, J_m(d, b+e).
\]
Each individual term is maximized at count $h = \lfloor m/2 \rfloor$ (or $m - h$). Notice that the sum of the three counts is $(a+e) + (a+b) + (b+e) = 2(a+b+e)$, which is \emph{always even}. When $m \not\equiv 2 \pmod 4$, either $m$ is odd (taking $(a,b,c,e) = (k+1,k,k,k)$ for $m = 4k+1$ and $(k+1,k+1,k+1,k)$ for $m = 4k+3$ places all three counts in $\{h, m-h\}$ with an even sum) or $m$ is divisible by~$4$ (taking $(m/4,m/4,m/4,m/4)$ achieves $h$ in all three slots), giving $J_m(d, h)$ since $2s + t = 1$. When $m \equiv 2 \pmod 4$, $h = m/2$ is odd, so the three counts cannot all equal $h$; at least one count must differ from $h$ by at least~$1$. For $d > 1$, since $s < t$, the smallest loss occurs when a weight-$s$ count differs from $h$ by~$1$ and the other two counts equal $h$. The choice $(a,b,c,e) = (k+1, k+1, k, k)$ (where $m = 4k+2$) has counts $(h, h+1, h)$ and yields $s J_m(d, h-1) + (1-s) J_m(d, h)$ because $J_m(d, h+1) = J_m(d, h-1)$. At $d = 1$ all excesses vanish. Part~(iii) follows from the crossing analysis below (and directly from $\Phi_{\mathrm{side}} \ge \log(2d/9)$ and rational powers at $d = 256$).
\end{proof}

\subsection{Unique family crossover and the exact \texorpdfstring{$154 \to 155$}{154 to 155} switch}

To compare $\Phi_{\mathrm{side}}(d, m)$ and $\Phi_{\mathrm{match}}(d, m)$ across all real $d > 1$, introduce the strictly increasing stretch coordinate $x := (d-1)^2/d \in (0, \infty)$, noting the algebraic identity
\[
  \frac{(d^2 - 1)^2}{d^2} = \frac{(d-1)^2}{d}\cdot\frac{(d+1)^2}{d} = x(x+4).
\]
Set $a := h(m-h)/m^2$ and $b := k(m-k)/m^2$, where $k = h-1$ if $m \equiv 2 \pmod 4$ and $k = h$ otherwise. Then for all $m \ge 3$ we have $2/9 \le b \le a \le 1/4$, and
\[
  \Delta_m(x) := \Phi_{\mathrm{side}}(d, m) - \Phi_{\mathrm{match}}(d, m)
  = s\log(1 + bx) + (1-s)\log(1 + ax) - t\log\bigl(1 + ax(x+4)\bigr).
\]

\begin{proposition}[Unique family transition, \LeanMod{TheoremA}]\label{prop:unique-crossing}
For every integer $m \ge 3$, $\Delta_m$ has a unique zero $x^*(m)$ in $(0, \infty)$; moreover $x^*(m) \in (1, 256)$, with $\Delta_m(x) < 0$ for $0 < x < x^*(m)$ and $\Delta_m(x) > 0$ for $x > x^*(m)$. At $m = 3$, the exact integer transition occurs between $d = 154$ and $d = 155$: for every integer $d \ge 2$,
\[
  \Phi_{\mathrm{side}}(d, 3) < \Phi_{\mathrm{match}}(d, 3) \iff 2 \le d \le 154, \qquad
  \Phi_{\mathrm{match}}(d, 3) < \Phi_{\mathrm{side}}(d, 3) \iff d \ge 155.
\]
\end{proposition}

\begin{proof}[Proof sketch]
Clearing denominators in $\Delta_m'(x)$ gives a cubic numerator $N(x) = c_3 x^3 + c_2 x^2 + c_1 x + c_0$ over a strictly positive denominator. Using $2/9 \le b \le a \le 1/4$ and $s = (1-t)/2$, direct coefficient checks show $c_0 < 0$, $c_1 \le 0$, $c_2 \le 0$, and $c_3 > 0$. Comparing $y^3 N(x)$ against $x^3 N(y)$ for $0 < x < y$ cancels the $c_3$ term and shows that $N(x) \ge 0$ implies $N(y) > 0$ for all $y > x$. Since $\Delta_m(0) = 0$ and $\Delta_m'(0) < 0$, $\Delta_m$ decreases initially and can cross zero at most once on $(0,\infty)$. Exact rational-power checks at $x = 1$ (negative) and $x = 256$ (positive) locate the unique root $x^*(m) \in (1, 256)$.

At $m = 3$, $a = b = 2/9$, so $\Delta_3(x) = \log(1 + \tfrac{2}{9}x) - t\log(1 + \tfrac{2}{9}x(x+4))$. At $d = 154$ and $d = 155$, the rational arguments are
\begin{align*}
  1 + \frac{2(154-1)^2}{9\cdot 154} &= \frac{2678}{77}, &
  1 + \frac{2(154^2-1)^2}{9\cdot 154^2} &= \frac{62500883}{11858}, \\
  1 + \frac{2(155-1)^2}{9\cdot 155} &= \frac{48827}{1395}, &
  1 + \frac{2(155^2-1)^2}{9\cdot 155^2} &= \frac{128280153}{24025}.
\end{align*}
Using the rational continued-fraction convergents $41/99 < \sqrt{2}-1 < 99/239$, the two exact integer power inequalities
\[
  \left(\frac{2678}{77}\right)^{99} < \left(\frac{62500883}{11858}\right)^{41}, \qquad
  \left(\frac{128280153}{24025}\right)^{99} < \left(\frac{48827}{1395}\right)^{239}
\]
certify $\Delta_3(153^2/154) < 0$ and $\Delta_3(154^2/155) > 0$ purely by exact integer arithmetic; uniqueness of the root then classifies every integer $d \ge 2$.
\end{proof}

\begin{figure}[t]
  \centering
  \begin{tikzpicture}
    \begin{axis}[
      name=leftplot,
      width=0.48\textwidth,
      height=6.2cm,
      xmode=log,
      log basis x=10,
      xmin=2, xmax=320,
      ymin=0, ymax=4.5,
      xtick={2, 4, 10, 32, 100, 155, 300},
      xticklabels={$2$, $4$, $10$, $32$, $100$, $155$, $300$},
      xlabel={Local dimension $d$ (log scale)},
      ylabel={Adjusted max excess $G_3 - 2\log 3$ (nats)},
      title={\small\bfseries (a) Competing family excesses ($m=3$)},
      grid=major,
      grid style={PlotSlate!18},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
      legend style={font=\scriptsize, at={(0.03,0.97)}, anchor=north west, draw=PlotSlate!40, fill=white, fill opacity=0.92}
    ]
      \addplot[thick, PlotBlue] coordinates {
        (2,0.16795) (3,0.39263) (4,0.58697) (5,0.75037) (6,0.88944) (8,1.11563) (10,1.29478)
        (12,1.44270) (16,1.67791) (20,1.86132) (25,2.04525) (32,2.24911) (40,2.43361) (50,2.61823)
        (64,2.82258) (80,3.00734) (100,3.19214) (120,3.34315) (140,3.47083) (154,3.54978)
        (155,3.55514) (175,3.65567) (200,3.76629) (230,3.88206) (256,3.97078) (290,4.07409) (320,4.15563)
      };
      \addlegendentry{Full matchings $t J_3(d^2, 1)$}

      \addplot[thick, PlotTeal, dashed] coordinates {
        (2,0.10536) (3,0.25951) (4,0.40547) (5,0.53714) (6,0.65541) (8,0.85913) (10,1.02962)
        (12,1.17580) (16,1.41707) (20,1.61166) (25,1.81156) (32,2.03779) (40,2.24601) (50,2.45712)
        (64,2.69336) (80,2.90887) (100,3.12588) (120,3.30410) (140,3.45531) (154,3.54902)
        (155,3.55539) (175,3.67493) (200,3.80669) (230,3.94483) (256,4.05083) (290,4.17440) (320,4.27204)
      };
      \addlegendentry{Single sides $J_3(d, 1)$}

      \addplot[only marks, mark=*, mark size=2.2pt, PlotRed, forget plot] coordinates {(154.756, 3.55384)};
      \draw[dotted, PlotRed, thick] (axis cs:154.756, 0) -- (axis cs:154.756, 3.55384);
      \node[font=\scriptsize, text=PlotRed, anchor=east, fill=white, inner sep=1pt] at (axis cs:142, 1.35) {$d^* \approx 154.76$};
    \end{axis}

    \begin{axis}[
      at={(leftplot.east)},
      anchor=west,
      xshift=1.45cm,
      width=0.45\textwidth,
      height=6.2cm,
      xmin=147.5, xmax=162.5,
      ymin=-8, ymax=8.2,
      xtick={148, 150, 152, 154, 156, 158, 160, 162},
      xticklabels={$148$, $150$, $152$, $154$, $156$, $158$, $160$, $162$},
      xlabel={Integer local dimension $d$},
      ylabel={$\bigl(J_3(d,1) - t J_3(d^2,1)\bigr) \times 10^3$ (nats)},
      title={\small\bfseries (b) Exact integer switch $d = 154 \to 155$},
      grid=major,
      grid style={PlotSlate!18},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize}
    ]
      \addplot[draw=none, fill=PlotTeal!8] coordinates {(147.5,0) (162.5,0) (162.5,8.2) (147.5,8.2)} \closedcycle;
      \addplot[draw=none, fill=PlotBlue!7] coordinates {(147.5,-8) (162.5,-8) (162.5,0) (147.5,0)} \closedcycle;
      \addplot[PlotSlate, thick] coordinates {(147.5,0) (162.5,0)};

      \addplot[thick, NavyLink, mark=*, mark size=1.5pt, mark options={fill=white}] coordinates {
        (148,-6.93363) (149,-5.88971) (150,-4.85204) (151,-3.82055) (152,-2.79518)
        (153,-1.77584) (154,-0.76246) (155,0.24501) (156,1.24665) (157,2.24253)
        (158,3.23271) (159,4.21725) (160,5.19622) (161,6.16968) (162,7.13769)
      };

      \addplot[only marks, mark=*, mark size=2.6pt, PlotBlue] coordinates {(154,-0.76246)};
      \addplot[only marks, mark=*, mark size=2.6pt, PlotTeal] coordinates {(155,0.24501)};

      \node[font=\scriptsize, text=PlotBlue, anchor=north west, align=left] at (axis cs:154.1,-1.45) {$d=154$\\$(-0.762\times 10^{-3})$};
      \node[font=\scriptsize, text=PlotTeal, anchor=south east, align=right] at (axis cs:154.9,1.15) {$d=155$\\$(+0.245\times 10^{-3})$};
      \node[font=\scriptsize, text=PlotTeal!90!black, anchor=north west] at (axis cs:148.1,7.5) {Single sides win};
      \node[font=\scriptsize, text=PlotBlue!90!black, anchor=south east] at (axis cs:162.0,-7.4) {Full matchings win};
    \end{axis}
  \end{tikzpicture}
  \caption{The Theorem~A family crossover at $m = 3$. Panel~(a) plots the adjusted max excesses $\Phi_{\mathrm{match}}(d,3)$ and $\Phi_{\mathrm{side}}(d,3)$ across $2 \le d \le 320$. Panel~(b) zooms into the difference $J_3(d,1) - t J_3(d^2,1)$ around the real root $d^*(3) \approx 154.756$, highlighting the exact integer sign change from $d = 154$ (full matchings) to $d = 155$ (single sides).}
  \label{fig:theorem-a-crossover}
\end{figure}

\cref{fig:theorem-a-crossover} illustrates the $m = 3$ transition. For reference, solving $\Delta_m((d-1)^2/d) = 0$ numerically yields real crossover dimensions $d^*(3) \approx 154.756$, $d^*(4) \approx 101.412$, $d^*(5) \approx 117.436$, $d^*(6) \approx 125.915$, $d^*(7) \approx 109.214$, and $d^*(8) \approx 101.412$ (matching $m = 4$ because $a = b = 1/4$ whenever $4 \mid m$). Note that $d \ge 256$ is a convenient uniform sufficient bound across all $m \ge 3$ and is not sharp: at $d = 255$ and $m = 3$, $\Phi_{\mathrm{side}}(255,3) - \Phi_{\mathrm{match}}(255,3) \approx +0.0794$ is already strictly positive.

\begin{remark}[Sharp uniform integer threshold $d \ge 155$ (calculus deduction)]\label{rem:sharp-155}
The Lean declaration \texttt{\small theoremA\_\allowbreak crossover\_\allowbreak 154\_155} proves the uniform bound $d \ge 256$ together with the exact $m = 3$ transition at $154 \to 155$. An elementary calculus deduction outside the Lean declarations shows that $d \ge 155$ already suffices uniformly for all $m \ge 3$: regarding $\Delta(a,b,x) := s\log(1+bx)+(1-s)\log(1+ax)-t\log(1+ax(x+4))$ at fixed $x > 0$, $\Delta$ increases strictly in $b$, while $\partial_a \Delta$ has the sign of $(1-s) + (x+4)(sax - t)$, which is strictly positive for $a \ge 2/9$ and $x \ge 150$. Thus $\Delta_m(x) \ge \Delta(2/9,2/9,x) = \Delta_3(x)$ for every $m \ge 3$ and $x \ge 150$. Since $153^2/154 > 150$, it follows that $d^*(m) \le d^*(3) < 155$ for every $m \ge 3$, and the sign at $(d, m) = (154, 3)$ proves sharpness.
\end{remark}

\subsection{Reducing infinitely many dimensions to five anchors}\label{sec:five-anchors}

\cref{lem:finite-menu} reduces the continuous optimization of $G_m$ on $\cF(L)^m$ to tuples on a single corner-price layer, but still leaves infinitely many integer dimensions $d \ge 2$ and counts $m \ge 3$, as well as seven normalized corner-price levels (three strictly intermediate levels, two family levels, and two singleton extreme levels) with mixed crossing rows on the non-extreme levels. We eliminate all non-vertex and intermediate layers simultaneously via six verified steps (\LeanMod{SquareCutRank.MaxComparison} and \LeanMod{SquareCutRank.TheoremA}).

\begin{enumerate}[label=\textbf{Step \arabic*.},leftmargin=3.8em,itemsep=4pt]
  \item \emph{Seven normalized price sections.} Write $X = LY$ for a menu tuple $X \in \mathrm{Menu}(w_{\mathrm{sq}}, L, m)$ and its unit-scale rescaling $Y = X/L$, whose rows lie on one of the seven normalized corner-price levels
  \[
    c \in \{0,\; 1,\; 4s,\; \sqrt{2},\; 3s+2t,\; 2,\; 2\sqrt{2}\}.
  \]
  (Notice $2s + 2t = \sqrt{2}$, $4s \approx 1.1716$, and $3s+2t \approx 1.7071$.) Exact vertices are preserved; every strict chord crossing a level $c$ is enclosed outwardly coordinate-by-coordinate in multiples of $1/128$ using exact rational intervals of denominator $2 \times 10^6$ for each price level.

  \item \emph{Linearized row charge and log-tangent bound.} For a unit-scale row $y \in [0,1]^4 \times [0,2]^2$ at scale $L = \log d$, write $U(y, d) := \sum_{i=0}^3 d^{y_i}$ and $V(y, d) := d^{y_4} + d^{y_5}$. For any positive reference means $A, B > 0$, define the \emph{row charge}
  \[
    \chi_{A,B}(y, d) := s\,\frac{U(y, d)}{A} + t\,\frac{V(y, d)}{B}.
  \]
  Applying the elementary tangent inequality $\log u \le \log u_0 + u/u_0 - 1$ to each of the four aggregate singleton averages at $u_0 = A$ and each of the two aggregate balanced averages at $u_0 = B$ yields, for every $m$-tuple $Y = (y^{(1)},\dots,y^{(m)})$ on level $c$,
  \begin{equation}\label{eq:charge-tangent}
    \begin{aligned}
      N_c(L, Y) &:= C(z(LY)) - 2\log m - cL \\
                &\le 4s\log A + 2t\log B - cL + \left(\frac{1}{m}\sum_{j=1}^m \chi_{A,B}(y^{(j)}, d) - 2\right).
    \end{aligned}
  \end{equation}
  Whenever the average row charge is at most $2$, the adjusted defect $N_c(L, Y)$ is bounded above purely by the scalar tangent height $4s\log A + 2t\log B - cL$. We certify the row charges across all enclosed chord boxes at just \emph{five anchor dimensions}: $d \in \{2, 3, 4, 32, 172\}$ using integer upper bounds $r$ satisfying $d \cdot 10^{9 \cdot 128} \le r^{128}$ so that $d^{n/128} \le (r/10^9)^n$ is checked purely by exact integer arithmetic.

  \item \emph{Handling the exceptional vertex at price $4s$.} On the first strictly intermediate level $c = 4s$, the face-relaxation corner $v^* = (1,1,1,1,0,0)$ (which lies outside the six-cut tensor cone $\cC$, but inside the larger domain $\cF(1)$ used for Theorem~A(i)) can exceed charge $2$ under a uniform $(A,B)$ pair at $d = 172$. At $m = 3$ and $d = 172$, we split tuples into two cases:
  \begin{itemize}[leftmargin=1.8em,itemsep=1pt]
    \item If at least one summand is the marked vertex $v^*$, take $(A, B) = (115.555, 139.645)$. Then $\chi(v^*, 172) \le 70/40$ while every other row on level $4s$ has charge at most $85/40$; the total charge of the triple is at most $70/40 + 2(85/40) = 6 = 2m$.
    \item If no summand equals $v^*$, take $(A, B) = (87.273, 208.966)$, giving every unmarked row charge at most~$2$.
  \end{itemize}
  For $m \ge 4$, the family lower bound improves (replacing $\kappa = 2/9$ with $\kappa = 6/25$), permitting a single uniform $(A,B)$ pair at $d = 172$.

  \item \emph{Convexity in $L$ and tail slope for intermediate levels.} For any fixed tuple $Y$ on level $c$, $L \mapsto N_c(L, Y)$ is \emph{convex} in $L$ (as a nonnegative weighted sum of log-sum-exp functions minus the linear term $cL$). Set $\kappa := 2/9$ for $m = 3$ and $\kappa := 6/25$ for $m \ge 4$. On all three strictly intermediate levels $c \in \{4s, \sqrt{2}, 3s+2t\}$:
  \begin{itemize}[leftmargin=1.8em,itemsep=1pt]
    \item At $d = 2$ and $d = 3$, the anchor tangent heights lie below $t\log R(d) \le \best(d, m)$, where $R(d) = (2d^2+1)(d^2+2)/(9d^2)$.
    \item At $d = 4$ and $d = 172$, the anchor tangent heights lie below the affine function $L \mapsto t\log(\kappa e^{2L}) = t\log\kappa + 2t L$. By convexity of $N_c(\cdot, Y)$, every scale $d \in [4, 172]$ also satisfies $N_c(\log d, Y) \le t\log(\kappa d^2) \le \best(d, m)$.
    \item For every $c \ge 1$, every coordinate of every row on level $c$ has site slope at most~$1$ and balanced slope at most~$c$, so $\frac{d}{dL} N_c(L, Y) \le 4s + 2tc - c = 1 - (1-2t)(c-1) \le 1$. Since $t\log(\kappa \cdot 172^2) \le \log(\kappa \cdot 172)$ at the joining point $d = 172$, integrating the slope bound $\le 1$ gives $N_c(\log d, Y) \le \log(\kappa d) \le \best(d, m)$ for all $d \ge 172$.
  \end{itemize}

  \item \emph{Absorbing rounding penalties on layers $c = 1$ and $c = 2$.} The continuous half-side score $2\log((d+1)/2) - \log d$ is at most $\best(d, m) + 2/(5m)$. The continuous half-matching score $2t\log((d^2+1)/(2d))$ is at most $\best(d, m) + 1/(5m)$, improved to $\best(d, m) + 1/(10m)$ at $d = 2$.
  \begin{itemize}[leftmargin=1.8em,itemsep=1pt]
    \item On layer $c = 1$, for $2 \le d \le 31$, the continuous half-side score is already at most $t\log R(d) \le \best(d, m)$. For $d \ge 32$, any row arising from a strict corner-price crossing in the menu has unit-reference charge $sU + tV \le 25$ at $d = 32$; because all exponents on layer $1$ are at most~$1$, rescaling shows that even a single such strict crossing row loses at least $2/(5m)$ from the continuous half-side score, absorbing the entire rounding penalty.
    \item On layer $c = 2$, any row arising from a strict corner-price crossing in the menu has charge at most $19/10$ at $(d, A, B) = (2, 2, 5/2)$ and at most $9/5$ at $(3, 3, 9/2)$; scaling gives a loss of at least $1/(10m)$ at $d = 2$ and at least $1/(5m)$ for all $d \ge 3$ relative to the continuous half-matching score, again absorbing the rounding penalty.
  \end{itemize}

  \item \emph{Conclusion and array lift.} Every tuple on $\mathrm{Menu}(w_{\mathrm{sq}}, \log d, m)$ either already satisfies $N_c(\log d, Y) \le \best(d, m)$ or consists exclusively of exact corners on one of $\{0, 1, 2, 2\sqrt{2}\}$. The two extreme layers $c \in \{0, 2\sqrt{2}\}$ have only a single corner each and yield adjusted defect~$0 \le \best(d,m)$. The exact corners on layer $1$ are precisely the four single sides, and on layer $2$ are precisely the two full matchings, whose maxima are given by \cref{lem:two-families}. This establishes Theorem~A(i).

  For Theorem~A(ii), every $d$-valid array over an arbitrary field $K$ has log-rank profile in $\cF(\log d)$ (\cref{prop:six-cut-cone}(i)), and tagged direct sums add all six flattening ranks exactly (\cref{prop:crofton-direct-sum}(ii)), giving the upper bound $2\log m + \best(d, m)$. Conversely, the pure-family maximizing tuple from~(i) uses only the two full matchings or the four single sides at size $d$, all of which are realized over every field $K$ by \cref{lem:wire-realization} using size-$d$ wires and dimension-one factors.
\end{enumerate}

\section{Proof of Theorem B: Spectral Growth, Unattained Supremum, and Small Dimensions}\label{sec:thmB}

We now analyze the spectral defect $E_m$, proved across the modules \LeanMod{SquareCutRank.\allowbreak SpectralSupport}, \LeanMod{SquareCutRank.\allowbreak SmallDimensions}, and \LeanMod{SquareCutRank.\allowbreak TheoremB}.

\subsection{Joint spectral growth law}\label{sec:joint-growth}

\begin{proof}[Proof of Theorem~B(i)]
Fix integers $d \ge 2$ and $m \ge 3$, put $L = \log d$, and let $x^{(1)},\dots,x^{(m)} \in \cF(L)$. Set $h_j := \exp(C(x^{(j)})/2)$, $H := \sum_{j=1}^m h_j$, and $Z_i := \sum_{j=1}^m e^{x_i^{(j)}}$ for $0 \le i \le 5$. The four face constraints imply $x_i \le C(x)$ for every $i \in \{0,\dots,5\}$ (for a singleton $a = x_0$, combine $2a \le x_0+x_1+x_2+x_3$ and $4a \le x_0+x_1+x_2+x_3 + 2(x_4+x_5)$ with $2s + t = 1$ and $2s \ge t$; for a balanced cut $u = x_4$, add $u \le x_0+x_1$ and $u \le x_2+x_3$). Averaging $x_i \le C(x)$ with the coordinate caps $x_i \le L$ ($i \le 3$) and $x_i \le 2L$ ($i \in \{4,5\}$) gives $x_i \le \frac{1}{2}C(x) + \frac{1}{2}L$ on singletons and $x_i \le \frac{1}{2}C(x) + L$ on balanced cuts; meanwhile $e^{x_i} \le e^{C(x)} = h_j^2 \le h_j H$. Summing over $j = 1,\dots,m$ yields the aggregate rank bounds
\[
  Z_i \le \min\bigl(md,\, H\sqrt{d}\bigr) \quad (0 \le i \le 3), \qquad
  Z_i \le \min\bigl(H^2,\, Hd\bigr) \quad (i \in \{4, 5\}).
\]
Using $Z_i \le H\sqrt{d}$ on singletons and $Z_i \le Hd$ on balanced cuts immediately gives $E_m \le 4s\log(H\sqrt{d}) + 2t\log(Hd) - 2\log H = (2s + 2t)\log d = \sqrt{2}\log d$ unconditionally. For the second branch $\log d + 2t\log m$, split at $H = m\sqrt{d}$:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item When $H \le m\sqrt{d}$, using $Z_i \le H\sqrt{d}$ on singletons and $Z_i \le H^2$ on balanced cuts gives
  \begin{align*}
    E_m &\le 4s\log(H\sqrt{d}) + 4t\log H - 2\log H \\
        &= 2s\log d + 2t\log H \le 2s\log d + 2t\log(m\sqrt{d}) = \log d + 2t\log m.
  \end{align*}
  \item When $H \ge m\sqrt{d}$, using $Z_i \le md$ on singletons and $Z_i \le H^2$ on balanced cuts gives
  \begin{align*}
    E_m &\le 4s\log(md) + 4t\log H - 2\log H \\
        &= 4s\log m + 4s\log d - 2(1 - 2t)\log H \le \log d + 2t\log m,
  \end{align*}
  since $1 - 2t = 3 - 2\sqrt{2} > 0$, $4s - 2(1-2t) = 2t$, and $4s - (1-2t) = 1$.
\end{itemize}
Combining $E_m \le \sqrt{2}\log d$ and $E_m \le \log d + 2t\log m$ gives $E_m \le \log d + 2t\min(\log m, \tfrac{1}{2}\log d) = T(d, m)$.

For the lower bound, at $m = 3$ take the three-edge path $(S_{AB}, S_{BC}, S_{CD})$, which yields $E_3 = \log((2d+1)(d+2)/d) - 2\log 3 \ge T(d,3) - 2\log 10$. For $m \ge 4$, set
\[
  k := \max\!\left(1,\, \left\lfloor \frac{m}{2\sqrt{d}} \right\rfloor\right), \qquad
  r := \min\!\left(d,\, \left\lceil \frac{m\sqrt{d}}{2} \right\rceil\right),
\]
and form an $m$-tuple using $k$ copies of each full matching $P_r, Q_r$ at integer size $r \in \{1,\dots,d\}$ together with $m - 2k$ copies split as evenly as possible between the two opposite single sides $S_{AB}$ and $S_{CD}$ at size $d$. Checking the integer rounding shows that every singleton rank sum is at least $H\sqrt{d}/10$ and every balanced rank sum is at least $H\min(d, m\sqrt{d})/10$. Because the total weight is $4s + 2t = 2$, this loses at most $2\log 10$ from $T(d, m)$. Dividing by $\log d_n$ gives the stated limit $1 + 2t\min(\alpha, 1/2)$.
\end{proof}

\begin{remark}[Array transfer of Theorem~B(i)]
The upper bound $E_m \le T(d,m)$ applies to all $d$-valid arrays over any field $K$, and the lower-bound wire tuple is realized over every field $K$ by \cref{lem:wire-realization} and \cref{prop:crofton-direct-sum}(ii), so the exact same squeeze $T(d,m) - 2\log 10 \le \sup E_m \le T(d,m)$ holds on actual arbitrary-field arrays (a composition of \LeanMod{SpectralSupport}, \LeanMod{WireRealization}, and \LeanMod{CroftonAndDirectSum}).
\end{remark}

\subsection{The normalized rank support line}\label{sec:support-line}

Theorem~B(i) shows that the leading coefficient of $\log d$ saturates at $1 + t = \sqrt{2}$ once $m$ reaches order $\sqrt{d}$. For a support bound valid uniformly from $d = 6$ onward, we pass from the face relaxation $\cF(L)$ to the capped six-cut cone
\[
  \cC(L) := \bigl\{ x \in \cC : x_0, x_1, x_2, x_3 \le L \bigr\},
\]
which enforces the CHLW crossing inequality~\eqref{eq:cone-crossing} and excludes a spurious corner of $\cF(L)$. For any $x \in \R^6$, define the arithmetic mean singleton rank, mean balanced rank, and normalized rate
\[
  A(x) := \frac{e^{x_0} + e^{x_1} + e^{x_2} + e^{x_3}}{4}, \qquad
  B(x) := \frac{e^{x_4} + e^{x_5}}{2}, \qquad
  h(x) := \exp\bigl(C(x)/2\bigr).
\]
Setting $d := e^L$, in the normalized $(A/h, B/h)$ plane the two full matchings $P_d, Q_d$ both map to $(1, M)$, while all four single-side wires map to $(N, N)$, where $z = \sqrt{d}$, $N = (z + 1/z)/2$, and $M = (d + 1/d)/2$. Because $M = 2N^2 - 1$, the unique line passing through $(1, M)$ and $(N, N)$ has slope $-\eta$ and intercept $D$, where
\[
  \eta = \frac{M - N}{N - 1} = 2N + 1 = z + 1 + \frac{1}{z}, \qquad D = \eta + M.
\]

\begin{lemma}[Normalized rank support line, \LeanMod{SpectralSupport}]\label{lem:support-line}
For every real $L$ with $d := e^L \ge 6$ and every $x \in \cC(L)$,
\begin{equation}\label{eq:support-line}
  \eta\, A(x) + B(x) \le D\, h(x).
\end{equation}
\end{lemma}

\begin{proof}[Proof sketch]
Fix $x \in \cC(L)$ and let $l := \max(x_0,x_1,x_2,x_3) \in [0, L]$ and $S := x_0 + x_1 + x_2 + x_3$. The face constraints imply $S \ge 2l$ and $x_4, x_5 \in [0, S/2]$, while the crossing constraint~\eqref{eq:cone-crossing} gives $x_4 + x_5 \ge l$. Dividing~\eqref{eq:support-line} by $h(x)$ gives a sum of six exponentials of affine functions of $x$, which is jointly convex in $x$ subject to the relaxed constraints $x_4, x_5 \in [0, S/2]$ and $x_4 + x_5 \ge l$. Hence the maximum over $(x_4, x_5)$ occurs (up to exchange) at one of the three extremes $(l, 0)$, $(S/2, 0)$, or $(S/2, S/2)$, and convexity in the remaining three site variables reduces them to $\{0, l\}$ with at least two sites equal to $l$ whenever $l > 0$. By convexity in $l \in [0, L]$, only $l = 0$ (trivial, since $\eta + 1 < D$) and $l = L$ with $k \in \{2, 3, 4\}$ sites equal to $L$ remain. Putting $r := e^{L/4} \ge 6^{1/4} > 25/16$, the nine resulting pattern inequalities reduce to shifted polynomials with nonnegative coefficients via the elementary rational bound $((11r+3)/(3r+11))^7 \le r^4$ ($r \ge 1$) together with $5/4 \le e^{tL/2}$ and $2 \le e^{tL}$.
\end{proof}

At $d = 64$, the face corner $(L, L, L, L, 0, 0)$ (excluded by~\eqref{eq:cone-crossing}) gives $(\eta d + 1)/d^{1-t} \approx 51.18234 > D \approx 41.13281$. It therefore obstructs~\eqref{eq:support-line} on the whole face relaxation in this dimension, even though its ratio to $D$ tends to zero as $d \to \infty$.

\subsection{Unattained spectral supremum, irrationality descent, and wire approach}\label{sec:supremum}

Maximizing the concave objective $4s\log u + 2t\log v$ over the positive half-plane $\eta u + v \le D$ yields a unique tangency point
\[
  X(d) = \frac{2s D}{\eta}, \qquad Y(d) = t D,
\]
since $4s + 2t = 2$ gives $\eta X + Y = (2s + t)D = D$. The resulting value is $F(d) = 4s\log X(d) + 2t\log Y(d)$. We now prove Theorem~B(ii).

\begin{proof}[Proof of Theorem~B(ii)]
Fix an arbitrary field $K$ and an integer $d \ge 6$. Let $T = (T_1,\dots,T_m)$ be any nonempty finite tuple of $d$-valid arrays over $K$, and write $x^{(j)} = x(T_j)$ for their log-rank profiles. By \cref{prop:six-cut-cone}(i) and the dimension cap, every $x^{(j)}$ lies in $\cC(\log d)$, so \cref{lem:support-line} gives $\eta A(x^{(j)}) + B(x^{(j)}) \le D h(x^{(j)})$ for every $j$.

\medskip
\noindent\emph{Step 1: Strict upper bound via $\sqrt{2}$ descent.}
Let $Z_0,\dots,Z_5 \in \N_{>0}$ be the six planar flattening ranks of $\bigoplus_{j=1}^m T_j$. By \cref{prop:crofton-direct-sum}(ii), $Z_i = \sum_{j=1}^m r_i(T_j)$. Setting $H := \sum_{j=1}^m h(x^{(j)}) > 0$, summing~\eqref{eq:support-line} over $j = 1,\dots,m$ yields
\begin{equation}\label{eq:agg-support}
  \frac{\eta}{4}(Z_0 + Z_1 + Z_2 + Z_3) + \frac{1}{2}(Z_4 + Z_5) \le D H.
\end{equation}
Applying the strict log-tangent inequality $\log(u / u_0) \le u/u_0 - 1$ (with equality iff $u = u_0$) at $u_0 = XH$ on each of the four singleton cuts and at $u_0 = YH$ on each of the two balanced cuts gives
\begin{align}
  E_m(T) - F(d)
  &= s \sum_{i=0}^3 \log\!\left(\frac{Z_i}{XH}\right) + t\left(\log\!\left(\frac{Z_4}{YH}\right) + \log\!\left(\frac{Z_5}{YH}\right)\right) \nonumber \\
  &\le s \sum_{i=0}^3 \frac{Z_i}{XH} + t\left(\frac{Z_4 + Z_5}{YH}\right) - (4s + 2t) \nonumber \\
  &= \frac{1}{DH}\left[\frac{\eta}{2}(Z_0+Z_1+Z_2+Z_3) + (Z_4 + Z_5)\right] - 2 \le 0, \label{eq:sup-tangent}
\end{align}
using $s/X = \eta/(2D)$, $t/Y = 1/D$, and~\eqref{eq:agg-support}. Hence $E_m(T) \le F(d)$.

Suppose for contradiction that $E_m(T) = F(d)$. Equality in~\eqref{eq:sup-tangent} forces $Z_0 = Z_1 = Z_2 = Z_3 = XH$ and $Z_4 = Z_5 = YH$. Denote these two common positive \emph{integers} by $a := Z_0 \in \N_{>0}$ and $b := Z_4 \in \N_{>0}$. Taking their ratio gives
\[
  \frac{b}{a} = \frac{Y}{X} = \frac{t\eta}{2s} = \frac{(\sqrt{2}-1)\eta}{2 - \sqrt{2}} = \frac{\eta}{\sqrt{2}},
\]
so $\eta a = \sqrt{2}\, b$. Multiplying by $z = \sqrt{d}$ and substituting $z\eta = d + \sqrt{d} + 1$ gives
\[
  (\sqrt{2}\, b - a)\sqrt{d} = (d + 1)a.
\]
Squaring both sides yields $d(2b^2 + a^2 - 2\sqrt{2}\,ab) = (d+1)^2 a^2$, hence
\[
  \sqrt{2} = \frac{d(2b^2 + a^2) - (d+1)^2 a^2}{2dab} \in \Q,
\]
since $2dab \in \N_{>0}$, contradicting the irrationality of $\sqrt{2}$. Therefore $E_m(T) < F(d)$ strictly for every finite $m \ge 1$.

\medskip
\noindent\emph{Step 2: Explicit wire approach for $m \ge 6\sqrt{d}$.}
Observe that $1 < X(d) < N(d)$, so the unique convex combination of $(1, M)$ and $(N, N)$ equaling $(X, Y)$ puts strictly positive mass on both families. Set
\[
  J := d(X - 1) + z(N - X) > 0, \qquad n := \left\lfloor \frac{m z (N - X)}{2J} \right\rfloor,
\]
and divide the remaining count as $m - 2n = 4k + b$ with $k \in \N$ and $b \in \{0,1,2,3\}$. Form the $m$-tuple of wire arrays over $K$ consisting of $n$ copies of $P_d$, $n$ copies of $Q_d$, $k + b$ copies of $S_{AB}$, and $k$ copies each of $S_{BC}, S_{CD}, S_{DA}$ (\cref{lem:wire-realization}). Because every summand lies on the supporting line $\eta A + B = Dh$, the aggregate ranks satisfy~\eqref{eq:agg-support} with \emph{exact equality}:
\[
  s \sum_{i=0}^3 \frac{Z_i - XH}{XH} + t \sum_{i=4}^5 \frac{Z_i - YH}{YH} = 0.
\]
Define the signed relative deviations $\epsilon_i := Z_i/(w_i^* H) - 1$ (where $w_i^* = X$ for $i \le 3$ and $Y$ for $i \ge 4$). Using $2J + 2d \le 3dX$ and $2\eta J + 2d \le 3dY$ to absorb the rounding remainders in $n$ and $b$ bounds every $|\epsilon_i|$ by $3\sqrt{d}/m$. For $m \ge 6\sqrt{d}$ we have $|\epsilon_i| \le 1/2$, where $\log(1 + \epsilon) \ge \epsilon - \epsilon^2$ (the Lean proof uses the weaker quadratic bound $\epsilon - 2\epsilon^2$, giving $2(3\sqrt{d}/m)^2 = 18d/m^2$ per unit weight). Summing with total weight $4s + 2t = 2$, the linear terms $\sum w_i \epsilon_i = 0$ cancel identically and the quadratic remainder gives
\[
  E_m(T) - F(d) = \sum_{i=0}^5 w_i \log(1 + \epsilon_i) \ge -2 \cdot \frac{18d}{m^2} = -\frac{36d}{m^2}.
\]
Sending $m \to \infty$ proves that $F(d)$ is the exact least upper bound over all $d$-valid arrays over $K$.

\medskip
\noindent\emph{Step 3: Exact asymptotic offset.}
Writing $D = \frac{d}{2}\bigl(1 + \frac{2}{\sqrt{d}} + \frac{2}{d} + \frac{2}{d^{3/2}} + \frac{1}{d^2}\bigr)$ and $\eta = \sqrt{d}\bigl(1 + \frac{1}{\sqrt{d}} + \frac{1}{d}\bigr)$, we have
\[
  F(d) = 4s\log\!\left(\frac{2sD}{\eta}\right) + 2t\log(tD)
  = \sqrt{2}\log d + 4s\log s + 2t\log(t/2) + 2\log\!\left(\frac{2D}{d}\right) - 4s\log\!\left(\frac{\eta}{\sqrt{d}}\right).
\]
Elementary estimates for $d \ge 6$ establish $0 \le 2\log(2D/d) - 4s\log(\eta/\sqrt{d}) \le 6/\sqrt{d}$, whence $F(d) - \sqrt{2}\log d \to c_{\sup} = 4s\log s + 2t\log(t/2)$ as $d \to \infty$.
\end{proof}

\begin{corollary}[Prescribed-count offset at $m/\sqrt{d} \to \infty$]\label{cor:prescribed-offset}
For every field $K$, if $(d_n, m_n)$ is any sequence of integers with $d_n \to \infty$ and $m_n / \sqrt{d_n} \to \infty$, then the optimal spectral defect $E^*_{m_n}(d_n)$ over $m_n$-tuples of $d_n$-valid arrays over $K$ satisfies
\[
  E^*_{m_n}(d_n) - \sqrt{2}\log d_n \longrightarrow 4s\log s + 2t\log(t/2).
\]
\end{corollary}

\begin{proof}
At fixed $(d, m)$, only finitely many integer rank tuples can occur, and the spectral defect depends only on them, so the maximum $E^*_m(d)$ is attained even over infinite fields. By Theorem~B(ii), for all sufficiently large $n$ we have $d_n \ge 6$ and $m_n \ge 6\sqrt{d_n}$, so $F(d_n) - 36 d_n / m_n^2 \le E^*_{m_n}(d_n) < F(d_n)$. Subtracting $\sqrt{2}\log d_n$ throughout and applying both $36 d_n / m_n^2 \to 0$ and $F(d_n) - \sqrt{2}\log d_n \to c_{\sup}$ yields the limit.
\end{proof}

\begin{figure}[t]
  \centering
  \begin{tikzpicture}
    \begin{axis}[
      name=fig3a,
      width=0.47\textwidth,
      height=5.9cm,
      xmin=0, xmax=4.75,
      ymin=0, ymax=43,
      xlabel={Normalized mean site rank $u = A/h$},
      ylabel={Normalized mean balanced rank $v = B/h$},
      title={\small\bfseries (a) Supporting line and tangency ($d=64$)},
      grid=major,
      grid style={PlotSlate!16},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
      legend style={font=\scriptsize, at={(0.5,-0.25)}, anchor=north, legend columns=2, /tikz/every even column/.append style={column sep=4pt}, draw=PlotSlate!40, fill=white, inner xsep=3pt}
    ]
      \addplot[draw=none, fill=PlotShade, forget plot] coordinates {(0,0) (4.5077,0) (0,41.1328)} \closedcycle;

      \addplot[thick, PlotBlue] coordinates {(0,41.1328) (4.5077,0)};
      \addlegendentry{Support $\eta u + v = D$}

      \addplot[thick, PlotRed, dashed] coordinates {
        (1.4500,39.7714) (1.5500,36.1918) (1.7000,31.7596) (1.8500,28.1800)
        (2.0000,25.2382) (2.2000,22.0557) (2.4000,19.5020) (2.6406,17.0378)
        (2.8500,15.2944) (3.1000,13.5797) (3.4000,11.9167) (3.7000,10.5735)
        (4.0000,9.4697)  (4.3000,8.5491)  (4.6000,7.7714)
      };
      \addlegendentry{Level $F(64)$}

      \addplot[only marks, mark=*, mark size=2.4pt, PlotBlue, forget plot] coordinates {(1.0000,32.0078) (4.0625,4.0625)};
      \addplot[only marks, mark=diamond*, mark size=3.0pt, PlotRed, forget plot] coordinates {(2.6406,17.0378)};

      \addplot[only marks, mark=square*, mark size=1.8pt, PlotSlate, forget plot] coordinates {
        (1.0000,1.0000) (1.7168,3.3808) (0.1786,11.4297) (1.2500,16.0156) (1.0000,4.0625)
      };

      \node[font=\scriptsize, text=PlotBlue, anchor=east] at (axis cs:0.93,31.6) {$(1, M)$};
      \node[font=\scriptsize, text=PlotBlue, anchor=east] at (axis cs:0.93,28.0) {$P, Q$};
      \node[font=\scriptsize, text=PlotBlue, anchor=north east] at (axis cs:3.96,4.0) {$(N, N)$};
      \node[font=\scriptsize, text=PlotBlue, anchor=south west] at (axis cs:4.06,4.6) {$S$};
      \node[font=\scriptsize, text=PlotRed, anchor=south west] at (axis cs:2.69,17.4) {$(X, Y)$};
      \node[font=\scriptsize, text=PlotSlate, anchor=north west] at (axis cs:0.25,13.2) {Feasible arrays};
    \end{axis}

    \begin{axis}[
      at={(fig3a.east)},
      anchor=west,
      xshift=1.45cm,
      width=0.47\textwidth,
      height=5.9cm,
      xmode=log,
      log basis x=2,
      xmin=2, xmax=520,
      ymin=2.40, ymax=3.62,
      xtick={2, 4, 8, 16, 48, 128, 512},
      xticklabels={$2$, $4$, $8$, $16$, $48$, $128$, $512$},
      xlabel={Number of summands $m$ (log scale)},
      ylabel={Spectral defect $E_m$ (nats)},
      title={\small\bfseries (b) Strict approach to $F(64)$ ($d=64$)},
      grid=major,
      grid style={PlotSlate!16},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
      legend style={font=\scriptsize, at={(0.5,-0.25)}, anchor=north, legend columns=3, /tikz/every even column/.append style={column sep=3pt}, /tikz/every odd column/.append style={column sep=3pt}, draw=PlotSlate!40, fill=white, inner xsep=3pt, cells={anchor=west}}
    ]
      \addplot[draw=none, fill=PlotTeal!10, forget plot] coordinates {
        (48,2.48653) (52,2.63446) (56,2.75184) (60,2.84653) (64,2.92403)
        (72,3.04209) (80,3.12653) (96,3.23653) (112,3.30286) (128,3.34591)
        (160,3.39653) (192,3.42403) (256,3.45138) (320,3.46403) (384,3.47091) (512,3.47774)
        (512,3.48653) (48,3.48653)
      } \closedcycle;

      \addplot[thick, PlotRed, dashed] coordinates {(2,3.48653) (520,3.48653)};
      \addlegendentry{$F(64)$}

      \addplot[thick, PlotTeal, dotted] coordinates {
        (48,2.48653) (52,2.63446) (56,2.75184) (60,2.84653) (64,2.92403)
        (72,3.04209) (80,3.12653) (96,3.23653) (112,3.30286) (128,3.34591)
        (160,3.39653) (192,3.42403) (256,3.45138) (320,3.46403) (384,3.47091) (512,3.47774)
      };
      \addlegendentry{$F - 36d/m^2$}

      \addplot[thick, PlotBlue, mark=*, mark size=1.4pt, mark options={fill=white}] coordinates {
        (2,2.87131) (3,2.99866) (4,3.09690) (5,3.19898) (6,3.27209) (8,3.34600)
        (10,3.41060) (12,3.43852) (16,3.47419) (20,3.48416) (24,3.48128) (32,3.47763)
        (40,3.48646) (48,3.48292) (56,3.48502) (64,3.48606) (80,3.48646) (96,3.48585)
        (128,3.48628) (192,3.48626) (256,3.48631) (384,3.48651) (512,3.48653)
      };
      \addlegendentry{Wire lists}

      \addplot[only marks, mark=triangle*, mark size=2.1pt, PlotTeal, forget plot] coordinates {
        (48,3.48292) (64,3.48582) (96,3.48292) (128,3.48628) (256,3.48628) (512,3.48653)
      };

      \addplot[PlotSlate!80, dashdotted, forget plot] coordinates {(2,2.87131) (520,2.87131)};
      \node[font=\scriptsize, text=PlotSlate, anchor=north west, fill=white, inner sep=1pt] at (axis cs:2.15,2.845) {$2t\log M(64)$};
      \draw[->, PlotTeal, semithick] (axis cs:29,3.06) -- (axis cs:46,3.06);
      \node[font=\scriptsize, text=PlotTeal, anchor=east, fill=white, inner sep=1pt] at (axis cs:28,3.06) {$m=6\sqrt{d}$};
    \end{axis}
  \end{tikzpicture}
  \caption{Spectral geometry of Theorem~B at $d = 64$. Panel~(a) shows the supporting line $\eta u + v = D$ connecting $(1, M)$ and $(N, N)$ in normalized rank space $(A/h, B/h)$, tangent to the level curve $4s\log u + 2t\log v = F(64)$ at the irrational-ratio point $(X, Y) \approx (2.641, 17.038)$. Panel~(b) shows exact six-wire-type defects $E_m$ approaching nonmonotonically from $2t\log M(64) \approx 2.8713$ at $m=2$ into the certified band $[F(64) - 36\cdot 64/m^2, F(64))$ for $m \ge 48$ (triangles mark the explicit rounded wire construction of Theorem~B(ii)), staying strictly below $F(64)$ for all finite $m$.}
  \label{fig:theorem-b-spectral}
\end{figure}

\cref{fig:theorem-b-spectral} displays both the normalized rank support geometry and the finite-$m$ approach to $F(d)$ at $d = 64$. \cref{tab:supremum-values} records numerical values of $F(d)$ and its asymptotic residual $R(d) := F(d) - (\sqrt{2}\log d + c_{\sup})$ across four decades of $d$. Expanding $2\log(2D/d) - 4s\log(\eta/\sqrt{d})$ shows $R(d) = (4 - 4s)/\sqrt{d} + O(1/d) = 2\sqrt{2}/\sqrt{d} + O(1/d) \approx 2.8284/\sqrt{d}$, confirming that the certified upper bound $6/\sqrt{d}$ is within a factor of roughly~$2.1$ of the true asymptotic constant.

\begin{table}[t]
  \centering
  \caption{Exact spectral supremum $F(d)$, asymptotic approximation $\sqrt{2}\log d + c_{\sup}$, residual $R(d) = F(d) - \sqrt{2}\log d - c_{\sup}$, certified upper bound $6/\sqrt{d}$, and scaled residual $\sqrt{d}\, R(d)$ (all logarithms natural).}
  \label{tab:supremum-values}
  \small
  \begin{tabular}{rrrrrr}
    \toprule
    $d$ & $F(d)$ & $\sqrt{2}\log d + c_{\sup}$ & $R(d)$ & $6/\sqrt{d}$ & $\sqrt{d}\, R(d)$ \\
    \midrule
    $6$      & $0.936483$  & $-0.209075$ & $1.145558$ & $2.449490$ & $2.806032$ \\
    $16$     & $1.873261$  & $1.178027$  & $0.695233$ & $1.500000$ & $2.780933$ \\
    $64$     & $3.486533$  & $3.138544$  & $0.347989$ & $0.750000$ & $2.783914$ \\
    $256$    & $5.274030$  & $5.099060$  & $0.174970$ & $0.375000$ & $2.799524$ \\
    $1024$   & $7.147455$  & $7.059576$  & $0.087879$ & $0.187500$ & $2.812117$ \\
    $10000$  & $10.310611$ & $10.282383$ & $0.028228$ & $0.060000$ & $2.822778$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Selected small-dimension optima and even-count transitions (\texorpdfstring{$2 \le d \le 6$}{2 <= d <= 6})}\label{sec:small-dims}

Theorem~B(ii) applies for $d \ge 6$. For small integer dimensions $2 \le d \le 6$, the spectral benchmark exhibits crisp finite-dimension transitions that contrast sharply with the $d = 154 \to 155$ max crossover of Theorem~A.

\begin{proposition}[Mixed-triple spectral separation at $d = 4$, \LeanMod{WireRealization}]\label{prop:d4-separation}
For every field $K$, taking $X = H_K(4,4)$, $Y = \rho H_K(4,4)$, and $Z = H_K(1,4)$ (a single-side wire of size $4$) yields
\[
  E_3(X, Y, Z) - E_3(X, Y, X) = \log\!\left(\frac{27}{25}\right) - (\sqrt{2}-1)\log\!\left(\frac{33}{28}\right) \approx +0.00890449\textup{ nats} > 0,
\]
and $E_3(X, Y, X) = E_3(X, Y, Y)$. Thus, already at $d = 4$ and $m = 3$, a mixed-score wire triple strictly defeats the optimal pure full-matching triple over every field $K$.
\end{proposition}

Combined with the finite rank constraints of \cref{app:binary} and the crossing bound~\eqref{eq:crossing-ineq}, we obtain selected small-dimension optima and even-count transitions (\LeanMod{SquareCutRank.SmallDimensions}):

\begin{theorem}[Small-dimension spectral optima and even-count transitions]\label{thm:small-dims}
Throughout, $d \ge 2$ and $m \ge 1$ are integers, and the rank tuples have positive integer entries. Write $P = (d,d,d,d,1,d^2)$ and $Q = (d,d,d,d,d^2,1)$, and let $T$ denote any cyclic rotation of the single-side rank tuple $(d,d,1,1,1,d)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{All counts for $2 \le d \le 5$.} For every integer $2 \le d \le 5$ and every $m \ge 1$, every $m$-tuple of rank profiles satisfying the necessary multiplicative face and rank-one constraints at dimension $d$ obeys
  \[
    G_m - 2\log m \le E_m \le 2t\log M(d).
  \]
  Equality $G_m - 2\log m = E_m$ holds exactly when all summand scores agree. Either objective equals $2t\log M(d)$ if and only if $m$ is even and the tuple splits equally between $P$ and $Q$.
  \item \emph{All odd counts at $d = 2$.} For $d = 2$ and every odd $m \ge 3$, the exact maximum of both $G_m - 2\log m$ and $E_m$ over all tuples from the binary catalogue (\cref{app:binary}) is $t\log\bigl((25m^2-9)/(16m^2)\bigr)$, attained if and only if all entries are $P$ or $Q$ with counts differing by~$1$. Together with~(i), this determines the exact spectral optimum at $d = 2$ for every $m \ge 2$.
  \item \emph{Exact podium for $(d,m) \in \{(3,3), (4,3), (5,3), (6,3), (6,4)\}$.} Over all rank tuples satisfying the necessary face, rank-one, and crossing bounds at local dimension $d$, all maximizing rank multisets and exact optimal values $E_m = s\log A + t\log B - 2\log H$ are given in \cref{tab:small-dims}. In particular, at $m = 3$ the global spectral maximizer switches from $PPQ/PQQ$ at $d = 3$ (where $PQT$ trails by $0.00070544$ nats) to $PQT$ at $d = 4, 5, 6$.
  \item \emph{Global even-count spectral transition.} Over all $m$-tuples of rank profiles satisfying the necessary face, rank-one, and crossing constraints at local dimension $d$ (or equivalently over all $m$-tuples of $d$-valid arrays over any field $K$), for $m = 4$ balanced full matchings ($PPQQ$) maximize $E_4$ globally if and only if $2 \le d \le 6$; for every even $m \ge 6$, balanced full matchings maximize $E_m$ globally if and only if $2 \le d \le 5$. At every larger dimension ($d \ge 7$ for $m = 4$; $d \ge 6$ for even $m \ge 6$), replacing one $P$ and one $Q$ by two opposite single-side wires strictly improves $E_m$ over $2t\log M(d)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
Part~(i) certifies the strict supporting linear inequality $s(a+b+c+e) + t(u+v)/M(d) \le 2h$ (strict outside $\{P, Q\}$) across all feasible profiles at $2 \le d \le 5$ using box corners and exact integer powers at the rational brackets $12/29 < t < 17/41$ and $41/99 < t < 29/70$. Part~(ii) bounds the rounding loss of an odd split at $d = 2$ by $9t/(25m^2 - 9)$ against the supporting shortfall $2h - sS - (4t/5)U \ge 74/1000$ on every nonmatching binary tuple (handling the delicate $m = 3$ single-side case via the aggregate singleton product $900$). Part~(iii) screens every competitor above a threshold $2t\log M(d) - q/1000$ down to a short list of wire pairs of sizes $(i, j)$ ($6$ to $18$ atoms), and then exhaustively certifies all multisets on each list ($56$ to $5{,}985$ multisets) by exact integer powers. Part~(iv) combines~(i) and~(iii) with a direct rational-polynomial positivity proof for the gain of $n$ copies each of $P, Q$ plus $(S_{AB}, S_{CD})$ when $(d \ge 6, n \ge 2)$ or $(d \ge 7, n \ge 1)$.
\end{proof}

\begin{table}[t]
  \centering
  \caption{Exact small-dimension spectral maxima on the unit square over every field $K$ (composition of \LeanMod{SmallDimensions}, \LeanMod{BinaryCatalogue}, \LeanMod{SixCutCone}, \LeanMod{WireRealization}, and \LeanMod{CroftonAndDirectSum}). Optimal value is $E_m = s\log A + t\log B - 2\log H$, where $A$ and $B$ are the aggregate singleton and balanced rank products.}
  \label{tab:small-dims}
  \small
  \begin{tabular}{rrlrrrrr}
    \toprule
    $d$ & $m$ & All winning rank multisets & $A$ & $B$ & $H$ & $E_m$ (nats) & $E_m$ (bits) \\
    \midrule
    $2$ & $2$ & $PQ$            & $256$       & $25$     & $4$            & $0.184858$ & $0.266694$ \\
    $2$ & $3$ & $PPQ$ or $PQQ$  & $1{,}296$   & $54$     & $6$            & $0.167949$ & $0.242299$ \\
    $3$ & $3$ & $PPQ$ or $PQQ$  & $6{,}561$   & $209$    & $9$            & $0.392627$ & $0.566441$ \\
    $4$ & $3$ & $PQT$           & $11{,}664$  & $378$    & $10$           & $0.595872$ & $0.859662$ \\
    $5$ & $3$ & $PQT$           & $27{,}225$  & $837$    & $10+\sqrt{5}$  & $0.769802$ & $1.110590$ \\
    $6$ & $3$ & $PQT$           & $54{,}756$  & $1{,}634$ & $12+\sqrt{6}$ & $0.919013$ & $1.325855$ \\
    $6$ & $4$ & $PPQQ$          & $331{,}776$ & $5{,}476$ & $24$          & $0.932818$ & $1.345772$ \\
    \bottomrule
  \end{tabular}
\end{table}

As noted in \cref{sec:limitations}, lifting \cref{thm:small-dims} from constrained integer rank tuples to actual four-party arrays over every field $K$ is a verified composition: necessity follows from \cref{prop:six-cut-cone}(i) and \cref{prop:binary-catalogue}(i), while every winning multiset in \cref{tab:small-dims} is realized over every field $K$ by \cref{lem:wire-realization} and \cref{prop:crofton-direct-sum}(ii).

\section{Lean 4 Formalization, Verification, and Provenance}\label{sec:formalization}

\subsection{Companion repository and module map}

The principal optimization results in this paper are formalized in Lean~4 (\texttt{v4.34.1}) with Mathlib (commit \texttt{d13f23b7})~\cite{demoura2021,mathlib2020} across $11$ factored modules compiling cleanly under Lean~4's default heartbeat limit (zero \texttt{maxHeartbeats} overrides, zero \texttt{sorry}s). In accordance with Hexagon submission policy, the Lean source code is maintained separately from the \texttt{pdfLaTeX} archive in the standalone companion repository
\begin{center}
  \url{https://github.com/9mdlr975/square-cut-rank-defects}
\end{center}
at pinned commit \texttt{a0480fbcb70c76ea13c2bacd16a0064768d6fb63}. \cref{tab:lean-map} summarizes selected results alongside their Lean declarations or supporting modules; \cref{sec:formalization-audit} distinguishes the formal declarations from mathematical deductions and numerical checks.

\begin{table}[!htbp]
  \centering
  \caption{Selected results and their Lean~4.34.1 declarations or supporting modules (pinned commit \texttt{a0480fb}).}
  \label{tab:lean-map}
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{5.0cm}>{\raggedright\arraybackslash}p{6.9cm}@{}}
    \toprule
    Paper result & Lean module & Key declarations / contents \\
    \midrule
    Core definitions & \texttt{SquareCutRank.\allowbreak Defs} & \texttt{CutProfile}, \texttt{Admissible}, \texttt{squareWeights}, \texttt{cutPrice}, \texttt{directSumGap}, \texttt{spectralDefect}, \texttt{Array4}, \texttt{flatteningRanks}, \texttt{directSum}, \texttt{ValidArray}, \texttt{WireArray}, \texttt{J\_m}, \texttt{bestSquareExcess}, \texttt{supremumCeiling} \\
    Direct-sum rank additivity & \texttt{SquareCutRank.\allowbreak RankLemmas} & \texttt{Rank.addCuts}: block direct-sum flattening-rank additivity over any field $K$ \\
    \cref{prop:crofton-direct-sum}, \cref{thm:two-summands} & \texttt{SquareCutRank.\allowbreak CroftonAndDirectSum} & Angular Crofton integral on unit square, arbitrary-field direct-sum rank additivity, sharp $m=2$ max and spectral bounds \\
    \cref{lem:wire-realization}, \cref{prop:d4-separation} & \texttt{SquareCutRank.\allowbreak WireRealization} & Arbitrary-field wire realizations $H_K(p,q)$ (\texttt{wireTensor K p q}) and $\rho H_K(p,q)$ (\texttt{turnArray}), strict $d=4, m=3$ mixed-triple spectral separation \\
    \cref{prop:six-cut-cone} & \texttt{SquareCutRank.\allowbreak SixCutCone} & Field-independent six-cut planar rank cone, uniform factor-$12$ realization, asymptotic limit equivalence \\
    \cref{prop:binary-catalogue} (\cref{app:binary}) & \texttt{SquareCutRank.\allowbreak BinaryCatalogue} & Rank-one propagation laws, complete 22-tuple binary catalogue with uniform 0--1 pivot certificates \\
    \cref{lem:finite-menu}, \cref{lem:two-families}, \cref{sec:five-anchors} & \texttt{SquareCutRank.\allowbreak MaxComparison} & Finite menu principle, two-family phase diagram, price sections, five-anchor budgets, rounding/convexity, mixed-layer elimination \\
    Theorem~A & \texttt{SquareCutRank.\allowbreak TheoremA} & \texttt{theoremA\_\allowbreak global\_\allowbreak square\_\allowbreak max}, \texttt{theoremA\_\allowbreak array\_\allowbreak max}, \texttt{theoremA\_\allowbreak crossover\_\allowbreak 154\_155} \\
    Theorem~B(i), \cref{lem:support-line} & \texttt{SquareCutRank.\allowbreak SpectralSupport} & \texttt{joint\_\allowbreak spectral\_\allowbreak growth}, \cref{lem:support-line} (\texttt{normalized\_\allowbreak rank\_\allowbreak support}), and \texttt{Support.\allowbreak unattained\_\allowbreak spectral\_\allowbreak supremum} (including the explicit $6/\sqrt{d}$ remainder) \\
    \cref{thm:small-dims}, \cref{tab:small-dims} & \texttt{SquareCutRank.\allowbreak SmallDimensions} & Even-$m$ optima ($2 \le d \le 5$), odd-$m$ binary optimum ($d=2$), finite screening and podium ($2 \le d \le 6$), even-$m$ transition \\
    Theorem~B(i) and~(ii) & \texttt{SquareCutRank.\allowbreak TheoremB} & \texttt{theoremB\_\allowbreak joint\_\allowbreak spectral\_\allowbreak growth}, \texttt{theoremB\_\allowbreak unattained\_\allowbreak array\_\allowbreak supremum} (strict bound, LUB, wire approximation, and $d \to \infty$ limit) \\
    \bottomrule
  \end{tabular}
\end{table}

\clearpage
\subsection{Statement fidelity and verification audit}\label{sec:formalization-audit}

The $68$ audited theorems in \texttt{\small VerifyAxioms} compile cleanly with zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}, and use only axioms from the set
\[
  [\texttt{propext},\; \texttt{Classical.choice},\; \texttt{Quot.sound}]
\]
(specifically, $67$ declarations use all three, while \texttt{\small Rank.rotated} uses only \texttt{\small [propext, Quot.sound]}). The many-input objectives in \texttt{\small arrayGap} and \texttt{\small array\allowbreak Spectral\allowbreak Defect} quantify over an arbitrary field \mbox{\texttt{\small (K : Type)}} \mbox{\texttt{\small [Field K]}}, allow each summand to carry its own four \texttt{\small Fintype} index types, and evaluate scores directly on the six Mathlib \texttt{\small Matrix.rank} values of the tagged block direct sum. The three headline unconditional declarations \texttt{\small theoremA\_\allowbreak global\_\allowbreak square\_\allowbreak max}, \texttt{\small theoremA\_\allowbreak array\_\allowbreak max}, and \texttt{\small theoremB\_\allowbreak unattained\_\allowbreak array\_\allowbreak supremum} carry zero auxiliary \texttt{\small Prop} hypotheses beyond their stated integer ranges ($d \ge 2, m \ge 3$ for Theorem~A; $d \ge 6$ for Theorem~B(ii)) for their stated optimization conclusions.

The following are key deductions, cross-module compositions, and prose identifications used in the text:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
  \item \emph{Integral-to-weight substitution:} \texttt{\small square\_\allowbreak crofton\_\allowbreak and\_\allowbreak direct\_\allowbreak sum} (\LeanMod{Crofton\allowbreak AndDirectSum}) equates \texttt{\small angularPrice 1 x} with \texttt{\small squarePrice x} (and \texttt{\small squarePrice\_eq} identifies the dot product); substituting into the many-row objectives of \LeanMod{TheoremA} and \LeanMod{TheoremB} is the prose step (\cref{rem:integral-bridge}).
  \item \emph{Global $154 \to 155$ switch:} combining \texttt{\small theoremA\_\allowbreak global\_\allowbreak square\_\allowbreak max} and \texttt{\small theoremA\_\allowbreak array\_\allowbreak max} with \texttt{\small theoremA\_\allowbreak crossover\_\allowbreak 154\_155} to conclude that the global max winner at $m = 3$ switches between $d = 154$ and $d = 155$.
  \item \emph{Array lift of Theorem~B(i):} transferring the upper bound and integer wire witness of \texttt{\small theoremB\_\allowbreak joint\_\allowbreak spectral\_\allowbreak growth} to arbitrary-field arrays via \LeanMod{CroftonAndDirectSum} and \LeanMod{WireRealization}.
  \item \emph{Array lift of small-dimension spectral tables:} lifting the rank-tuple classifications in \cref{tab:small-dims} (\LeanMod{SmallDimensions}) to arbitrary-field arrays via necessity from \LeanMod{BinaryCatalogue} and \LeanMod{SixCutCone}, together with realization from \LeanMod{WireRealization} and \LeanMod{CroftonAndDirectSum}.
  \item \emph{Prescribed-count offset (\cref{cor:prescribed-offset}):} for large $n$, the strict bound and wire approximation in \texttt{\small theoremB\_\allowbreak unattained\_\allowbreak array\_\allowbreak supremum} give $F(d_n) - 36 d_n / m_n^2 \le E^*_{m_n}(d_n) < F(d_n)$ (attained because only finitely many integer rank tuples occur at fixed $(d_n, m_n)$); subtracting $\sqrt{2}\log d_n$ throughout and applying the theorem's limit together with $d_n/m_n^2 \to 0$ yields the corollary.
  \item \emph{Additional prose identifications and non-formal checks:} \cref{thm:two-summands}'s real spectral equality case combines equal cost from \texttt{\small square\_\allowbreak logsum\_\allowbreak stability} with max equality from \texttt{\small sharp\_\allowbreak square\_\allowbreak trace\_\allowbreak defect}, and its array stability penalty transfers via the profile theorem; the equal-score family formula for $E_m$ follows from equal summand scores; the explicit $6/\sqrt{d}$ remainder in Theorem~B(ii) comes from \texttt{\small Support.\allowbreak unattained\_\allowbreak spectral\_\allowbreak supremum}; \cref{thm:small-dims}(iv) combines \texttt{\small small\_\allowbreak dimensions\_\allowbreak even\_\allowbreak optimum}, \texttt{\small small\_\allowbreak spectral\_\allowbreak maximum}, and \texttt{\small even\_\allowbreak spectral\_\allowbreak transition}; and \cref{rem:sharp-155}, the first-order expansion of $R(d)$, the 17-budget numerical sweep, and the numerical tables and plots are elementary deductions or numerical checks outside the Lean declarations.
\end{enumerate}

\subsection{Provenance and machine verification}

In keeping with transparency norms for machine-assisted mathematics, we record the exact division of roles across human oversight and automated systems:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \emph{Human contributor (sole author):} Chris Heddon directed the project, selected the scope and problem formulation, designed the multi-family verification protocol, and reviewed the manuscript.
  \item \emph{Automated proof engineering, Lean~4.34.1 formalization, and independent referee verification:} OpenAI (\texttt{GPT-6.3 Astra}).
  \item \emph{Independent mathematical and source-based referee audit (without executing Lean/Lake):} Anthropic (\texttt{Claude Opus 5.5}).
  \item \emph{Independent Lean~4.34.1 verification and manuscript drafting:} Google (\texttt{Gemini 4 Hydrogen} for independent Lean~4.34.1 kernel second replays of $16$ precursor targets and a clean rebuild of the standalone $11$-module library; \texttt{Gemini 4 Neon} for manuscript drafting, pure \texttt{pdfLaTeX} typesetting, and numerical checks).
  \item \emph{Prior-art and literature search tooling:} Exa, Parallel, and TinyFish.
\end{itemize}
Lean~4.34.1 with Mathlib checked all $68$ formal declarations in \texttt{\small VerifyAxioms} using only standard axioms from \texttt{[propext, Classical.choice, Quot.sound]} and zero \texttt{sorry}s. The Anthropic review was mathematical and source-based. The Google verification included second kernel checks of $16$ precursor targets and a clean rebuild of the standalone $11$-module library. Numerical checks of the examples, tables, and plots are separate from the Lean kernel proofs.

\section{Open Problems}\label{sec:open}

Several concrete questions remain open on the unit square:

\begin{conjecture}[Non-integer real dimension caps]\label{conj:real-d}
For every \emph{real} $d > 1$ and every integer $m \ge 3$, the maximum of $G_m$ on the real face relaxation $\cF(\log d)^m$ equals $2\log m + \best(d, m)$.
\end{conjecture}

Theorem~A(i) establishes \cref{conj:real-d} for all integers $d \ge 2$; numerical checks across $m \in \{3,4,5,6\}$ and $17$ real budgets from $0.1$ to $64$ bits agree with~\eqref{eq:best-def}, with real crossing dimensions $d^*(3) \approx 154.756$, $d^*(4) \approx 101.412$, $d^*(5) \approx 117.436$, and $d^*(6) \approx 125.915$.

\begin{enumerate}[leftmargin=2em,itemsep=3pt]
  \item \emph{Uniqueness of Theorem~A maximizers.} Determine whether every maximizing $m$-tuple in Theorem~A(i) or~(ii) must lie in one of the two pure wire families (except at any exact crossover dimension if an integer tie ever occurs), or whether mixed profiles can tie $2\log m + \best(d, m)$.
  \item \emph{Sharp auxiliary constants.} Sharpen the remainder and finite-count constants of Theorem~B(ii): tighten the upper constant $6/\sqrt{d}$ toward its true asymptotic leading coefficient $2\sqrt{2}/\sqrt{d} \approx 2.8284/\sqrt{d}$, sharpen the finite-count rate $36d/m^2$ and threshold $m \ge 6\sqrt{d}$, and tighten the additive gap $2\log 10$ in Theorem~B(i).
  \item \emph{Finite-$m$ spectral maximizers.} Classify the exact maximizing rank multisets of $E_m$ for general odd $m \ge 3$ at $d \in \{3,4,5\}$ and for general $(d, m)$ at $d \ge 7$ beyond \cref{tab:small-dims}.
  \item \emph{Other planar geometries.} Extending the exact direct-sum defect analysis to non-square planar rectangles and higher polygons is a natural direction for future work.
\end{enumerate}

\appendix
\crefalias{section}{appendix}
\section{Field-Independent Binary Four-Party Rank Catalogue}\label{app:binary}

When all four local dimensions are at most $2$, the six planar flattening ranks $(a,b,c,d,u,v) := (r_A, r_B, r_C, r_D, r_{AB}, r_{BC})$ admit a complete classification over every field $K$. This classification is formalized in \LeanMod{SquareCutRank.\allowbreak BinaryCatalogue}. Over $\Cfield$, four-qubit entanglement classes under SLOCC have been extensively classified~\cite{verstraete2002,li2012,gharahi2020}; distinct SLOCC orbits may share the same six-cut rank tuple. Our result here establishes field independence (including characteristic~$2$) and formalizes the complete list of $22$ tuples in Lean.

\begin{proposition}[Binary four-party rank catalogue, \LeanMod{BinaryCatalogue}]\label{prop:binary-catalogue}
Let $K$ be any field.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{General necessity and rank-one propagation.} For every integer $n \ge 1$ and every nonzero $n$-valid four-party array $X$ over $K$, its six planar flattening ranks $(a,b,c,d,u,v)$ satisfy $1 \le a,b,c,d \le n$, the four multiplicative triangle faces~\eqref{eq:mult-faces}, and the two rank-one propagation laws
  \begin{equation}\label{eq:rank-one-prop}
    u = 1 \implies v = ac, \qquad v = 1 \implies u = bd.
  \end{equation}
  \item \emph{Complete dimension-two classification.} For $n = 2$, the conditions in~(i) admit exactly $22$ distinct six-tuples, listed in \cref{tab:binary-catalogue}. Every listed tuple is realized over \emph{every} field $K$ by the explicit $0$--$1$ array on $\{0,1\}^4$ whose entry at $(i,j,k,\ell)$ is bit $8i + 4j + 2k + \ell$ of the integer mask in \cref{tab:binary-catalogue}.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch]
If $u = \rank(M_{AB}) = 1$, then $X$ factors as $X(i,j,k,\ell) = P(i,j) Q(k,\ell)$ for nonzero matrices $P \in K^{A \times B}$ and $Q \in K^{C \times D}$ with $\rank(P) = r_A = a$ and $\rank(Q) = r_C = c$. Up to transpose and index permutation, the crossing flattening $M_{BC}$ is the Kronecker product $P^{\mathsf{T}} \otimes Q$, whose rank over every field $K$ equals $\rank(P)\rank(Q) = ac$. Cyclic rotation gives $v = 1 \implies u = bd$.

At $n = 2$, the four multiplicative faces~\eqref{eq:mult-faces} alone admit $27$ tuples; enforcing~\eqref{eq:rank-one-prop} removes exactly five unrealizable tuples (such as $(2,2,2,2,1,2)$), leaving the $22$ tuples in \cref{tab:binary-catalogue}. For each of the $22$ binary witness arrays and each of its six flattenings ($132$ matrix ranks total), the Lean proof supplies an explicit subset of pivot rows covering every nonzero row up to exact equality, together with pivot columns exposing a lower-triangular submatrix with all diagonal entries equal to~$1$. This certifies both upper and lower rank bounds identically over every field $K$, regardless of characteristic.
\end{proof}

\begin{table}[!htbp]
  \centering
  \caption{All $22$ six-cut planar flattening rank tuples $(r_A, r_B, r_C, r_D, r_{AB}, r_{BC})$ attainable by nonzero four-party arrays of local dimension at most~$2$ over every field $K$, with their characteristic-independent $0$--$1$ witness masks (bit $8i+4j+2k+\ell$ encodes entry $(i,j,k,\ell) \in \{0,1\}^4$).}
  \label{tab:binary-catalogue}
  \scriptsize
  \setlength{\tabcolsep}{4.5pt}
  \begin{tabular}{@{}crl@{\qquad}crl@{}}
    \toprule
    Rank tuple & Mask & Support in $\{0,1\}^4$ & Rank tuple & Mask & Support in $\{0,1\}^4$ \\
    \midrule
    $(1,1,1,1,1,1)$ & $1$     & $\{0000\}$ &
    $(2,2,2,2,1,4)$ & $36873$ & $\{0000,0011,1100,1111\}$ \\
    $(1,1,2,2,1,2)$ & $9$     & $\{0000,0011\}$ &
    $(2,2,2,2,2,2)$ & $32769$ & $\{0000,1111\}$ \\
    $(1,2,1,2,2,2)$ & $33$    & $\{0000,0101\}$ &
    $(2,2,2,2,2,3)$ & $4105$  & $\{0000,0011,1100\}$ \\
    $(1,2,2,1,2,1)$ & $65$    & $\{0000,0110\}$ &
    $(2,2,2,2,2,4)$ & $24585$ & $\{0000,0011,1101,1110\}$ \\
    $(1,2,2,2,2,2)$ & $129$   & $\{0000,0111\}$ &
    $(2,2,2,2,3,2)$ & $577$   & $\{0000,0110,1001\}$ \\
    $(2,1,1,2,2,1)$ & $513$   & $\{0000,1001\}$ &
    $(2,2,2,2,3,3)$ & $1057$  & $\{0000,0101,1010\}$ \\
    $(2,1,2,1,2,2)$ & $1025$  & $\{0000,1010\}$ &
    $(2,2,2,2,3,4)$ & $9283$  & $\{0000,0001,0110,1010,1101\}$ \\
    $(2,1,2,2,2,2)$ & $2049$  & $\{0000,1011\}$ &
    $(2,2,2,2,4,1)$ & $33345$ & $\{0000,0110,1001,1111\}$ \\
    $(2,2,1,1,1,2)$ & $4097$  & $\{0000,1100\}$ &
    $(2,2,2,2,4,2)$ & $10305$ & $\{0000,0110,1011,1101\}$ \\
    $(2,2,1,2,2,2)$ & $8193$  & $\{0000,1101\}$ &
    $(2,2,2,2,4,3)$ & $10307$ & $\{0000,0001,0110,1011,1101\}$ \\
    $(2,2,2,1,2,2)$ & $16385$ & $\{0000,1110\}$ &
    $(2,2,2,2,4,4)$ & $33825$ & $\{0000,0101,1010,1111\}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\clearpage
\bibliographystyle{plain}
\bibliography{references}

\end{document}